\documentclass[11pt]{article}
\pdftrailerid{}
\newcommand{\mapdelim}[2]{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\mapdelim{parenleft}{0028}\mapdelim{parenright}{0029}
\mapdelim{bracketleft}{005B}\mapdelim{bracketright}{005D}
\mapdelim{braceleft}{007B}\mapdelim{braceright}{007D}
\mapdelim{floorleft}{230A}\mapdelim{floorright}{230B}
\mapdelim{ceilingleft}{2308}\mapdelim{ceilingright}{2309}
\mapdelim{slash}{002F}\mapdelim{radical}{221A}
\pdfglyphtounicode{summationtext}{2211}\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{producttext}{220F}\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{integraltext}{222B}\pdfglyphtounicode{integraldisplay}{222B}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Faster min-sum subset convolution by sharing rows},pdfauthor={},pdfcreator={},pdfproducer={}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\allowdisplaybreaks[1]
\newcommand{\lean}[1]{\ifmmode\text{\normalfont\small\ttfamily\detokenize{#1}}\else{\small\ttfamily\detokenize{#1}}\fi}
\newcommand{\cost}{O^*}
\newcommand{\bit}{\operatorname{bits}}

\newcommand{\wt}{\operatorname{wt}}
\newcommand{\xor}{\mathbin{\oplus}}
\newcommand{\dis}{\mathbin{\dot\cup}}
\newcommand{\ind}[1]{\mathbf{1}_{#1}}

\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\title{Faster min-sum subset convolution\\by sharing rows}
\author{}
\date{\vspace{-1.5em}December 2026}
\begin{document}
\maketitle

\begin{abstract}
We give a deterministic algorithm for all entries of the min-sum subset
convolution of two explicit tables of arbitrary signed integers. The worst-case
time is $O^*(2.808735^n)$ and the peak space is $O^*(2.579989^n)$.
In a record model both bounds allow a factor of $\beta+1$ times
a polynomial in the ground set size $n$, where $\beta$ is the bit
bound. Allowing polynomial factors in $n+\beta+2$ reduces both
bases by $3\cdot10^{-8}$.
The branch for very wide inputs, used alone, takes
$(n+2)^{O(1)}(2^n(\beta+1)+2^{O(n)})$ time at every precision.
A second algorithm takes $O^*(2.851786^n)$ time and
$O^*(2^n)$ peak space. All versions can return the smallest minimizing
index for each entry. The main algorithm partitions the work by cardinalities and
covers disjoint pairs by splits of the ground set. On one side of a split we
compute ordinary subset convolutions with cyclic coefficients. On the other
side we combine many rows of each product by flipping membership outside a
fixed right set. Each unwanted contribution can then be found by matching
two short lists. A deterministic choice of the flips controls both lists,
and additive shifts keep the number of matches small. Sums of squared
residuals certify exact counts in batches. A Lean~4 proof includes
first-order programs, work and space bounds, and the strict exponential
estimates.
\end{abstract}

\section{Introduction}

For $[n]=\{1,\ldots,n\}$, let $f,g:2^{[n]}\to\mathbb Z$ be explicit.
We want the entire table
\begin{equation}\label{eq:problem}
 h(S)=\min_{U\subseteq S} \bigl(f(U)+g(S\setminus U)\bigr)
 \qquad(S\subseteq[n]).
\end{equation}
Direct enumeration uses one sum for each coloring of the elements as left,
right or outside, hence exactly $3^n$ sums. Fast subset convolution over
a ring handles all these colorings in close to $2^n$ ring operations
\cite{bhkk}. Encoding a weight as an exponent, however, can make the
ring elements exponentially long in the number of bits of a weight.

\begin{theorem}\label{thm:main}
For $n,\beta\ge0$, let the input consist of two arrays of $2^n$ integers
of absolute value strictly less than $2^\beta$. One uniform deterministic algorithm writes
all of \eqref{eq:problem} with worst-case bounds
\[
 (n+\beta+2)^{O(1)}\,2.80873497^n\ \text{time},\qquad
 (n+\beta+2)^{O(1)}\,2.57998897^n\ \text{peak space}.
\]
This includes all preprocessing and conversion. There is no restriction
on the signs, multiplicities or relative sizes of the entries.
\end{theorem}

\paragraph{Model.}
Arrays are in lexicographic order of membership vectors, zero before one.
We write $\cost$ to suppress a polynomial in $n+\beta+2$ only. Time is on
a random-access machine with references to immutable records and exact
binary arithmetic charged by bit length. We allow a polynomial in the
address length for each access. The bound holds also for space measured
in bits. Section~\ref{sec:machine} describes the more specific machine of
the formal proof and its simulation. We give a single worst-case bound for
the whole computation. There is no advice, random tape, or preprocessing
shared between instances. The polynomial degree and the constant are large.

\begin{theorem}\label{thm:space}
With the inputs of Theorem~\ref{thm:main}, a uniform deterministic
algorithm computes the same output in $\cost(2.851786^n)$ worst-case
time and $\cost(2^n)$ peak space, including the arrays.
\end{theorem}

\begin{corollary}\label{thm:arg}
Under either pair of bounds, one can also return, for every $S$, the
smallest index of a submask attaining the minimum.
\end{corollary}

\begin{theorem}\label{thm:width}
For the work and peak storage meters of the formal machine,
the respective bounds in Theorem~\ref{thm:main} hold with the
polynomial factor reduced to $(n+2)^{O(1)}(\beta+1)^{4/3}$.
This also covers the least minimizing indices.
\end{theorem}

\begin{theorem}\label{thm:digits}
For all bit lengths one uniform deterministic algorithm computes
all values and least indices in worst-case time $Q\,2.808735^n$
and peak space $Q\,2.579989^n$, where
\[
              Q=(\beta+1)(n+\log(\beta+2)+2)^{O(1)}.
\]
At the bases of Theorem~\ref{thm:main}, one can use a factor
$(n+2)^{O_\epsilon(1)}(\beta+1)^{1+\epsilon}$ for any fixed
$\epsilon>0$.
\end{theorem}

\begin{theorem}\label{thm:linear}
On the record machine, all values and least indices can be computed
with a common factor $(n+2)^{O(1)}(\beta+1)$ in the work and peak
storage bounds. The respective exponential factors are
$2.808735^n$ and $2.579989^n$. When $\beta\ge2^{n^2+3n}$ the same
algorithm achieves $2^n$ for both factors.
\end{theorem}

\begin{theorem}\label{thm:additive}
For absolute constants $c,e$, one deterministic program computes
all values and least indices with work and cumulative allocation
on the record machine at most
\[
              (n+2)^e\bigl(2^n(\beta+1)+2^{cn}\bigr).
\]
\end{theorem}

Thus once $\beta\ge 2^{cn}$ this program takes input-linear work
for fixed-width tables up to a polynomial in $n$.

\begin{theorem}\label{thm:trade}
For any $0\le m\le n$ a fixed algorithm on the record machine
computes all values and least indices with worst-case bounds
\[
   3^{n-m}2.808735^m\ \text{work},\qquad
   2^n+2.579989^m\ \text{peak space},
\]
each multiplied by $(n+2)^{O(1)}(\beta+1)$.
At $m=\floor{2243n/3067}$ the exponential factors can be
taken to be $2.858890^n$ and $2^n$, respectively.
\end{theorem}

Section~\ref{sec:rates} gives the time bound in
Theorem~\ref{thm:main}. Section~\ref{sec:peak} gives the simultaneous
space bound by reusing storage between splits.
The space bound in Theorem~\ref{thm:space} matches the length of the
output up to polynomial factors. Section~\ref{sec:extensions} proves
Theorem~\ref{thm:space} by dividing the cuts among independent
passes. Section~\ref{sec:indices} proves Corollary~\ref{thm:arg}.
Section~\ref{sec:width} reduces the bit lengths of entire equality
queries. Section~\ref{sec:blocks} proves Theorem~\ref{thm:width}
by reusing the results across blocks of bits. Section~\ref{sec:digits}
proves Theorem~\ref{thm:digits} by handling long inputs separately.
It uses a deterministic vote to reduce the number of comparisons
between long integers and an exact test to keep every possible winner.
Section~\ref{sec:linear} proves Theorems~\ref{thm:linear}
and~\ref{thm:additive}. For very
wide digits we predict all the differences in each row, checking
only a short list of linear equations. Theorem~\ref{thm:trade}
then follows by using the linear precision algorithm at the leaves
of a recursion on the leading coordinates.

\paragraph{Earlier bounds.}
Table~\ref{tab:earlier} separates results for \eqref{eq:problem} from
results for a different parameter, the dimension $D$ of a square min-plus
matrix product. Stoian's reduction \cite[Theorem~1]{stoian} gives
\begin{equation}\label{eq:delta}
  (2+2^{-\delta})^n\,2^{O(\sqrt n\log(n+1))}
                         \operatorname{poly}(n,\beta)
\end{equation}
from a product algorithm taking
$D^{3-\delta}\operatorname{poly}(\log D,\beta)$ time, for fixed rational
$0<\delta<1$. For $\delta=.002$ and $.0005$, the first bases are
less than $2.9987$ and $2.9997$, respectively, with strict slack for
the subexponential factor. The first bound is Las Vegas in expectation.
The second is deterministic. These are the two instantiations in
\cite[Corollary~2 and Appendix~A]{stoian} using \cite{av}.

\begin{table}[tb]
\centering
\caption{Selected comparisons. In the top block the parameter is $n$
and polynomial factors in $n+\beta+2$ are omitted. In the lower block
the parameter is the matrix dimension $D$, and the times and models
are as reported by the respective authors. LV denotes Las Vegas expected
time.}\label{tab:earlier}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Subset convolution & Domain and guarantee & Time\\
\midrule
Direct enumeration & Signed, deterministic & $3^n$\\
Björklund et al.\ \cite{bhkk} & $[-M,M]$, deterministic & $2^n(M+1)$\\
Stoian \cite{stoian} & Signed, LV & $2.9987^n$\\
Stoian \cite{stoian} & Signed, deterministic & $2.9997^n$\\
Theorem~\ref{thm:main} & Signed, deterministic, $\cost(2.57998897^n)$ space & $2.80873497^n$\\
Theorem~\ref{thm:space} & Signed, deterministic, $\cost(2^n)$ space & $2.851786^n$\\
\midrule
Min-plus product & Domain and guarantee & Time\\
\midrule
Liu \cite{liuNov} & Real, deterministic & $O(D^{2.991627})$\\
Liu \cite{liuDec} & Polynomial magnitude, deterministic & $O(D^{2.8543})$\\
Liu \cite{liuDec} & Real, LV & $O(D^{2.8543})$\\
Liu \cite{liuDec} & Real, deterministic & $O(D^{2.8549})$\\
\bottomrule
\end{tabular}
\end{table}

For scale, substituting a product exponent $2.8543$ into
\eqref{eq:delta} gives $2+2^{-.1457}\simeq 2.90394$ before overhead.
This is a comparison of rates conditional on the product hypothesis.
The integer theorem in \cite{liuDec} assumes polynomial magnitude in
$D$. The real theorems charge operations on real registers. In
particular, one needs a bit analysis before invoking the transfer on
arbitrary binary inputs. The distinction also matters when comparing
with the polynomial-weight formal result accompanying \cite{av}
and later matrix algorithms such as \cite{sy}. Our proof uses no
min-plus matrix multiplication subroutine.

\paragraph{Ideas and relation to other work.}
We use bit refinement and modular tests, drawing on the matrix
algorithms of \cite{av,liuDec}. In particular, Liu
\cite[Section~4 and Appendix~A]{liuDec} uses a search over short
congruences and shares rows in ordinary matrix products to recover
sparse lists. Chan, Itakura, Ma and Yu \cite{cimy} and Carmel
\cite{carmel} use selected entries of ordinary subset convolution
for integer 3SUM. We use the squared-error test from the latter line
of work. Ordinary min-plus convolution on an interval, as in
\cite{liuInterval}, has a different index operation.

The useful symmetry here belongs to the ternary coloring. Fix part of a
coloring, including its right set. The remaining left positions can be
flipped with the outside positions. We exploit this symmetry twice.
First, the flips form orbits on which a single dense product serves
many receivers. Second, for a given flip, the donor left set on the
flipped positions \emph{equals the receiver's outside set there}.
That identity separates the unwanted contributions into two lists
with matching keys. Matching is inexpensive only if we can also afford
to report the matches. We control this last cost by choosing an additive
shift with the help of the dense products themselves, before doing any
reporting.

A further saving comes from letting the three colors have different
rates of inclusion in a smaller ground set. A deterministic family of
splits realizes the rates, at a cost inverse to the fraction of splits
that realize them for a fixed coloring. We choose all parameters by a
finite set of integer formulas. The somewhat close final inequalities are
given as a reproducible rational certificate in Section~\ref{sec:rates}.

\section{From minima to certified counts}\label{sec:scaling}
For three integer tables $X,Y,Z$ consider the simultaneous questions
\begin{equation}\label{eq:eq}
 \exists\,U\dis V=S\quad X(U)+Y(V)=Z(S),
 \qquad S\subseteq[n].
\end{equation}
Here $\dis$ indicates disjoint union. It suffices to compute a nonnegative
score which is positive precisely for the affirmative answers.

\begin{lemma}\label{lem:refine}
Two calls to \eqref{eq:eq} for each of $\beta+1$ stages suffice. The
tables in the calls have magnitude at most $2^{\beta+4}$, and the work
apart from the calls is $\cost(2^n)$.
\end{lemma}
\begin{proof}
Add $2^\beta$ to every input value. Each resulting integer has a
representation with $\beta+1$ bits, including leading zeros. Maintain
the minimum $H(S)$ for the prefixes read so far, initially zero.
On reading one more bit, every sum becomes twice its old value plus a
number in $\{0,1,2\}$. An attaining old cut gives an upper bound
$2H(S)+2$, and every cut gives a lower bound $2H(S)$. With the new
prefixes as $X,Y$, test $Z=2H$ and $Z=2H+1$. Choose the first attained
value in order, defaulting to $2H+2$. This proves the invariant, including
attainment in the default case. Finally subtract $2^{\beta+1}$. All table
scans and prefix operations have the stated cost.
\end{proof}

\paragraph{Example.}
On a one-element set, in the order $\varnothing,\{1\}$ let
$f=(-3,1)$ and $g=(0,2)$, with $\beta=2$. The shifted tables have
binary entries $(001,101)$ and $(100,110)$. The minimum for $\{1\}$
is successively $0,1,3,7$ as the bits are read, starting at length
zero. The two full sums for that set are $7$ and $9$. Removing the
shift gives $h=(-3,-1)$. When $n=0$ there is just one cut at every
stage. When $\beta=0$ all original entries are zero.

\paragraph{A local certificate.}
Suppose we have grouped the cuts into cells, each belonging to a single
output $S$. For a modulus $L\ge1$, keep just the terms with
$X+Y\equiv Z\pmod L$, writing $X,Y,Z$ for the three entries. For each
cell compute the six sums $M_{ij}=\sum X^iY^j$ over kept terms,
$i,j\ge0$, $i+j\le2$. The integer
\begin{equation}\label{eq:cert}
 M_{20}+M_{02}+2M_{11}-2Z(M_{10}+M_{01})+Z^2 M_{00}
                =\sum (X+Y-Z)^2
\end{equation}
vanishes exactly when every kept term is a solution. Then $M_{00}$
is the exact number of solutions in the cell, since all solutions pass
the congruence. This certifies an empty cell as well. For example,
residuals $-2,2$ both pass modulo two and have sum zero. Their squared
sum is eight, so the cell stays open. We will find new moduli for
open cells without inspecting individual terms.

\section{Covering the cuts by prescribed ranks}\label{sec:cover}

Call $(a,b,c)$ a profile if $a+b+c=n$ and $a\le b$. Run every
profile twice, in both orientations of $X,Y$. The colors have sizes
$a,b,c$ in the order left, right, outside. In this section prescribe
any integers $x,y,z$ with
\[
  0\le x\le a,\qquad 0\le y\le b,\qquad 0\le z\le c.
\]
These are the sizes of the three colors in a selected set of $d=x+y+z$
positions, called the suffix. The complement is the prefix of size
$m=n-d$. Within each part keep the original coordinate order. Use
\begin{align*}
  A&=a-x,& B&=b-y,& C&=c-z,& k&=x+y,\\
  K&=\binom{k}{x},&
  H&=\binom{d}{k}K,&
  R_0&=\binom{m}{B}2^{m-B},&
  Q&=\binom nd\bigg/\left(\binom ax\binom by\binom cz\right).
\end{align*}
Here $K$ is the number of terms in a cell, $H$ counts suffix
colorings, and $R_0$ counts disjoint prefix pairs with the prescribed
right size and \emph{any} left size. Finally $1/Q$ is the fraction
of suffix choices that fit any particular coloring of this profile.

\paragraph{Cells for one split.}
Write $X_{I,u}$ for the entry with prefix $I$ and suffix $u$, and
likewise for $Y,Z$. A cell is $(I,J,s)$ with $I\cap J=\varnothing$,
$|I|=A$, $|J|=B$, $|s|=k$. Its terms are
\begin{equation}\label{eq:cell}
 X_{I,u}+Y_{J,v}-Z_{I\cup J,s},
 \qquad u\dis v=s,\quad |u|=x.
\end{equation}
There are at most $3^m 2^d$ cells. Once we obtain the number of zeros
in each cell, add it at the corresponding output using the inverse
permutation of coordinates. Each counted zero witnesses \eqref{eq:eq}.
It remains to ensure that every witness occurs somewhere.

\begin{lemma}\label{lem:cover}
In $\cost(2^n)$ time one can construct a list of $\cost(Q)$ splits
covering every coloring with the given totals. This holds also when
$a>b$.
\end{lemma}
\begin{proof}
First work on a block of $h$ positions with local totals and local
suffix counts. Denote the corresponding numerator and denominator
of $Q$ by $N_h,F_h$ respectively, and assume $F_h>0$. Maintain
the list of uncovered local colorings. Choose a suffix of the local
size missing the fewest of them, breaking ties by enumeration order.
Each coloring is hit by exactly $F_h$ of the $N_h$ candidates, so
a step covers at least the fraction $F_h/N_h$ still open. In
$\floor{N_h/F_h}+1$ steps at least half are covered. Indeed, at
each step the number removed is at least the eventual remainder
times $F_h/N_h$. Thus
\[
                  (2h+1)(\floor{N_h/F_h}+1)
\]
steps suffice even if we continue after covering everything, since
$3^h<2^{2h+1}$. Building both lists and testing every candidate
against every remaining coloring costs $\cost(6^h)$ per step.

Before running this search, halve the ground set twice. More precisely,
at a node of size $n$ with at least one halving left, take blocks of
lengths $\floor{n/2},\ceil{n/2}$. Enumerate at most $(n+1)^6$
choices of the first block's three totals and three suffix counts.
The second gets the complementary counts. Keep feasible choices with
\begin{equation}\label{eq:blocks}
        F_1F_2\ \ge\ \binom ax\binom by\binom cz/(n+1)^3,
\end{equation}
using block subscripts. For fixed totals of the first block, summing
$F_1F_2$ over the suffix allocations gives the full product of the three
binomial coefficients, by splitting each selection between the blocks.
There are at most $(n+1)^3$ summands. Every coloring therefore has a
retained allocation. For each retained choice, recurse on both blocks
and take all concatenations of the two returned lists. At the leaves use
the greedy search, allowing blocks of length zero.

By the same splitting identity $N_1N_2\le\binom nd$, so
$(N_1/F_1)(N_2/F_2)\le(n+1)^3Q$. Induction bounds the list length
with $j$ halvings remaining by $L_j(n)Q$, where
\[
 L_0(n)=2(2n+1),\qquad L_{j+1}(n)=(n+1)^9 L_j(n)^2 .
\]
These are polynomials for $j\le2$. At a leaf of size $h\le\ceil{n/4}$
the number of greedy steps is $\cost(2^h)$, giving total time there
$\cost(12^h)=\cost(2^n)$. There are polynomially many calls.
At every node each list has length $\cost(2^n)$ since the corresponding
ratio is at most the number of masks. This also pays for generating
all concatenations. Factorials and tests of feasibility and frequency
cost polynomial time per allocation.
\end{proof}

Consequently it suffices to solve \eqref{eq:cell} on every split in
the list and accumulate the counts. Repacking each input and unpacking
a full table take $\cost(2^n)$ time per split, within
$\cost(3^m2^d)$. Repeated splits and the two orientations may count
a witness several times. We only use whether the final score is zero.
Even when $n=0$ the empty coloring has a covering split and the score
test is valid.

\section{Choosing the moduli}\label{sec:sieve}

We next reduce the work on a single split to a sequence of modular
moment computations. Set
\begin{equation}\label{eq:seeds}
 J_* = 67108864,\quad r=\floor{\log_2 K},\quad
 h=\floor{r/J_*},\quad P=2^h,\quad
 N=n+\beta+4 .
\end{equation}
Write $\bit(t)=2+\floor{\log_2 t}$ for $t\ge1$ and $\bit(0)=2$.
Use all primes in the interval $[P,U_*)$, where
\[
             w_0=20+4\bit(N+2),\qquad U_*=2^{h+w_0}.
\]
Thus $U_*$ is $P$ times a polynomial in $N+2$. Repeated uses of the
same prime are allowed.

\begin{lemma}\label{lem:primes}
The interval contains at least $4P(N+2)$ primes. The list can be
constructed deterministically in $\cost(P^2)$ bit operations.
\end{lemma}
\begin{proof}
For $w\ge1$ let $T$ be the product of all primes below $2^w$, raised
to the $w$th power. Every positive integer below $2^w$ divides $T$,
since it has fewer than $w$ prime factors counted with multiplicity.
If $2j<2^w$, then $T\ge2^j$. To see this for $j\ge1$, form the
differences
\[
 D_0(i)=T/i,\qquad D_{\ell+1}(i)=D_\ell(i)-D_\ell(i+1)
       \qquad(1\le i,\ i+\ell+1<2^w).
\]
In their respective domains these are positive integers, as induction
gives $D_\ell(i)=T\ell!/[i(i+1)\cdots(i+\ell)]$. At $i=j$ the ratio
$D_{\ell+1}(j)/D_\ell(j)=(\ell+1)/(j+\ell+1)$ is at most $1/2$
for $\ell<j$. Thus $1\le D_j(j)\le T/2^j$. If there are $\pi$
primes below $2^w$, then $T\le 2^{w^2\pi}$, giving $j\le w^2\pi$.

Take $w=h+w_0\le21(N+2)$ and $j=w^2\cdot 5(N+2)P$. Then
$2j\le4410(N+2)^3P<2^w$. Discarding primes below $P$ loses at most
$P$ candidates, proving the count. Trial division by all possible
smaller divisors through the interval takes $O(U_*^2)$ operations on
$O(w)$-bit integers. The proof's common multiple $T$ is never formed.
\end{proof}

\begin{lemma}\label{lem:sieve}
In $2n+1$ batches all cells can be certified. A batch uses
$O(J_* U_*)$ modular count computations and six final moment
computations. Each modulus is the product of a list of at most $J_*$
primes from the interval.
\end{lemma}
\begin{proof}
Start a batch with the currently uncertified cells and $L=1$.
Repeat the following $J_*$ times. For every candidate prime $p$
compute the sum of $M_{00}$ over these cells at modulus $Lp$.
Select a prime minimizing this sum and replace $L$ by $Lp$.
In the score, the number of true solutions is constant. A nonzero
residual has absolute value at most $2^{\beta+6}$, so at most
$\beta+6\le N+2$ distinct candidate primes divide it. A false
term passing modulo $Lp$ must both pass modulo $L$ and have $p$
as a divisor. This necessity holds even if $p$ divides $L$.
By averaging, the selected extension leaves at most a fraction
$1/(4P)$ of the previously passing false terms.

At most $K$ false terms per active cell were present initially, and
\[
                (4P)^{J_*}=2^{(2+h)J_*}\ge 2^{r+2}>2K.
\]
Now compute the six moments at the final modulus. By \eqref{eq:cert}
each cell failing certification accounts for at least one remaining
false term. At most half of the active cells therefore remain open.
Save the certified answers and repeat with a fresh modulus. There
are at most $3^m2^d<2^{2n+1}$ cells at the start.
\end{proof}

All candidates can use full arrays, with a scan over active cells to
score a trial. Keeping the chosen lists of primes and rebuilding previous
certificates when needed adds only a polynomial number of full scans
and moment calls. At depth $i$, for the modulus used in a call, put
\begin{equation}\label{eq:ambient}
       e=ih\le r\le k\le d,\qquad
       2^e\le L\le 2^{e+iw_0},\qquad M=2^{e+iw_0+1}.
\end{equation}
We will use a cyclic coefficient array of length $M\ge 2L$. Only
the $e$ bits of its length can contribute an exponential factor, since
$i\le J_*$ is bounded by an absolute constant. This remains true for
$h=0$, when $P=1$.

\section{The dense product}\label{sec:dense}

We need an ordinary subset convolution of two tables on $d$ positions,
with coefficients in $\mathbb Z[T]/(T^M-1)$. For clarity, $T$ here is
a formal variable. The ring retains all integer coefficients, including
signs. We use a concrete multiplication algorithm to account for its cost.

\begin{lemma}\label{lem:ring}
Let $M=2^\ell$ with $\ell$ polynomial in $n+\beta+2$, and suppose the
input coefficients have polynomial bit length. All entries of output rank $k$ can be computed in
\[
                 \cost\left(2^d\,2^\ell\right)
\]
time with polynomial bit length throughout.
\end{lemma}
\begin{proof}
For each $i=0,\ldots,k$, zero the first input off rank $i$ and the
second off rank $k-i$. Convolve by union, allowing intersections,
and add the results. On output rank $k$, the summands necessarily
have disjoint inputs. For union convolution split each input into its
zero and one slices $f_0,f_1$ and $g_0,g_1$ at the next bit. Recursively
compute the products of $f_0,g_0$ and of $f_0+f_1,g_0+g_1$. The zero
output slice is the first product, the one slice is the second minus
the first. This is the zeta and inverse zeta computation for union
\cite{bhkk}. All ranks of the intermediate outputs are retained. Per
rank pair this costs $2^d$ cyclic multiplications and $O(d2^d)$ additions
or subtractions of vectors of length $M$.

We describe the cyclic multiplier to specify the arithmetic and bit
costs. It is a polynomial transform of the kind studied by
Nussbaumer~\cite{nussbaumer}. Only rotations, integer additions,
subtractions, exact divisions by powers of two, and constant-length
products are needed for the coefficients.

For a call of length $2^\ell$ with $\ell<6$ use the direct cyclic
sum. Otherwise set
\[
 b=2^{\floor{\ell/2}},\qquad r=2^{\ceil{\ell/2}},\qquad
 v=4b,\qquad s=v/r .
\]
Here $s$ is either two or four. Write each input as $r$ consecutive
blocks of $b$ entries. Extend each block by zeros to length $v$.
On such arrays use the transform
\[
 \mathcal T(F)_{k,z}=\sum_{i=0}^{r-1} F_{i,(z+iks)\bmod v}
 \qquad(0\le k<r,\ 0\le z<v).
\]
Split into even and odd rows and transform each half with stride $2s$.
At frequency $k$ use row $k\bmod(r/2)$ of both results, adding the
even entry at $z$ to the odd entry at $(z+ks)\bmod v$. This follows by
substitution and $rs=v$. The base case has one row. Thus a transform
takes $O(rv(1+\log r))$ operations including copying its slices.

Transform both inputs. For each $k$ recursively multiply the two
transformed rows by cyclic convolution of length $v$. Transform this
array of products once more, obtaining $Y$. For every $k<r$ and
$0\le t<2b$ add
\begin{equation}\label{eq:decode}
       \frac{Y_{(-k)\bmod r,t}-Y_{(-k)\bmod r,t+2b}}{r}
       \quad\text{to output slot}\quad (kb+t)\bmod (rb).
\end{equation}
The output starts at zero.

To verify this step, denote the cyclic product of input blocks $i,j$
by $C$. Rotating two inputs by offsets $a,a'$ rotates their cyclic
product by $a+a'$, by reindexing the summation. Thus the contribution
of this pair to the numerator of \eqref{eq:decode} is
\[
    \sum_{x=0}^{r-1} W(t+x(i+j-k)s),\qquad
    W(z)=C(z)-C(z+v/2)
\]
with indices modulo $v$. If $r$ divides $i+j-k$, this sum is $rW(t)$.
Otherwise write $i+j-k=2^u w$ with $w$ odd and $2^u<r$. Translating
$x$ by $r/2^{u+1}$ modulo $r$ changes the sign of each term since
$W(z+v/2)=-W(z)$. The sum is zero. The ordinary product of the two
original blocks has degree at most $2b-2$, so for $0\le t<2b$ its
coefficient is $W(t)$. This proves exact divisibility and accounts for
both the carry to the next block and wraparound at the final block.

For the total cost, let $\ell'=\floor{\ell/2}+2$ be the child exponent.
There are $r$ children, with $r2^{\ell'}=4\cdot 2^\ell$. Since
$7(\ell'+1)\le6(\ell+1)$ and $4\cdot6^{10}<7^{10}$, the sum of
$(\ell'+1)^{10}2^{\ell'}$ over the children is at most
$(\ell+1)^{10}2^\ell$. There are at most $\ell+1$ levels. At each
node the transforms, row lookups, padding, reconstruction and addition
of the results take polynomial work per entry. In particular the
child rows can be indexed once by their row numbers.

On descent a transform increases the maximum magnitude by at most $r$.
Consequently the bit length of inputs to all calls grows by at most
$O((\ell+1)^2)$ beyond the initial bound. A cyclic product at length
$N'$ of entries bounded in magnitude by $V$ has magnitude at most
$N'V^2$. The last transform and reconstruction therefore also use
polynomial bit lengths. The union recursion increases the bit lengths
by only $O(d+\log(d+2))$ beyond the requirements of the cyclic products
and their inputs. This proves the stated bound.
\end{proof}

For \eqref{eq:ambient} the cost of one dense product is consequently
\begin{equation}\label{eq:oneproduct}
   \cost(2^d\,2^e).
\end{equation}
Indeed $\ell=e+iw_0+1$ and $2^{iw_0+1}$ is polynomial.

\section{Sharing rows and removing interference}\label{sec:share}

We now fix a split and a list of $i$ primes, hence $L,M,e$ in
\eqref{eq:ambient}. The task is to compute a particular moment
$M_{\mu\nu}$ from Section~\ref{sec:scaling} for every cell. Choose
$t$ with $0\le t\le e$, a binary $m\times t$ matrix, and $m$ integer
weights $W$. We will construct them later. For an address
$\lambda\in\{0,1\}^t$ let $D_\lambda$ be the support of its matrix
image over $\mathbb F_2$. Write $\phi(I)=\sum_{j\in I} W_j$. Use
least nonnegative residues
\[
  \xi(I,u)=(X_{I,u}+\phi(I))\bmod L,\quad
  \eta(J,v)=(Y_{J,v}+\phi(J))\bmod L,\quad
  \zeta(R,s)=(Z_{R,s}+\phi(R))\bmod L .
\]
For a true row with $R=I\dis J$ the phases cancel. For any such
three residues, regardless of their origin,
\begin{equation}\label{eq:carry}
 \xi+\eta\equiv\zeta\pmod L
 \quad\Longleftrightarrow\quad
 (\xi+\eta)\bmod M\ \in\ \{\zeta,\zeta+L\}.
\end{equation}
Indeed $0\le\xi+\eta\le 2L-2<M$ and the two targets are distinct
and less than $M$. The two readings may be implemented by separate
products. In particular there is no need for $L$ to divide $M$.

\subsection{One product per orbit}

A row is a disjoint prefix pair $(I,J)$, with $|J|=B$ and any left
size. The matrix gives the action
\begin{equation}\label{eq:action}
 \lambda\cdot(I,J)=(I_\lambda,J),\qquad
 I_\lambda= I\xor(D_\lambda\setminus J)
\end{equation}
where $\xor$ denotes symmetric difference. Each address acts as its
own inverse, and the product of two actions is their bitwise xor.
The orbit can contain rows of several left sizes. Take its leader
to be the row of smallest left index in a fixed binary order.

For each leader $(I,J)$ construct two arrays of polynomials. On every
suffix $u$ in the first and $v$ in the second, set
\begin{align}
 F(u)&=\sum_{\lambda\in\{0,1\}^t}
     \ind{|I_\lambda|=A,\ |u|=x}\,X_{I_\lambda,u}^{\mu}
                  T^{\xi(I_\lambda,u)},\label{eq:shared}\\
 G(v)&=Y_{J,v}^{\nu}T^{\eta(J,v)}.\notag
\end{align}
An exponent zero on a weight denotes the constant one, also at weight
zero. Form the dense product of Lemma~\ref{lem:ring}. For every row
$(I,J)$ of the orbit with $|I|=A$, and every $s$ of size $k$, read
the sum of its two coefficients specified by \eqref{eq:carry} with
target $\zeta(I\cup J,s)$. We call this the mixture at the receiver.

\begin{lemma}\label{lem:mix}
At a receiver $(I,J,s)$ the mixture is the sum over
$\lambda$ and $u\dis v=s$, $|u|=x$, $|I_\lambda|=A$, of
$X_{I_\lambda,u}^{\mu}Y_{J,v}^{\nu}$ subject to
\begin{equation}\label{eq:pass}
 L\mid X_{I_\lambda,u}+Y_{J,v}-Z_{I\cup J,s}
                 +\phi(I_\lambda)-\phi(I).
\end{equation}
Its contribution at address zero is the desired moment.
\end{lemma}
\begin{proof}
We may form \eqref{eq:shared} at the receiver, since moving from the
leader to the receiver just translates the entire address set by an
xor. The second array is unchanged. Expand the ordinary subset
convolution and use \eqref{eq:carry} and
$\phi(I\cup J)=\phi(I)+\phi(J)$. Address zero leaves $I$ unchanged.
\end{proof}

Repeated images of addresses are essential in this argument. Even
a nonzero address acting trivially at a receiver contributes a copy
to be removed. We can find leaders by checking the $2^t$ translates
of every disjoint pair and filtering on $|J|=B$. Enumerating these
translates to associate receivers to leaders, and reading every
requested coefficient, takes $\cost(3^m2^d)$ time since $t\le d$.
A list of several references to the same leader suffices for lookup.
Building the two arrays by adding monomials into a dictionary costs
$\cost(2^{d+t})$ per leader, within \eqref{eq:oneproduct}. These
charges do not require a separate dense array per receiver.

\subsection{Reporting the terms to subtract}\label{sec:join}

Fix a \emph{nonzero} address, put $D=D_\lambda$, and let
$E=I_\lambda$ be the donor left set, $R=I\cup J$ the receiver union.
On $D$ the donor is precisely the complement of $R$ within $D$.
Off $D$ the donor is the receiver's left set. This gives
\begin{equation}\label{eq:split}
       E\cap D=D\setminus R,\qquad
       E\setminus D\subseteq R\setminus D,\qquad
       J\setminus D=(R\setminus E)\setminus D.
\end{equation}
For each of $o=0,L$ make the following two lists. A key is a tuple,
and a residue in a key is taken modulo $M$.
\begin{itemize}
\item On the left take all $(E,R)$ satisfying the first two conditions
of \eqref{eq:split}, $|E|=A$, $|R|=A+B$. Cross these with the $H$
suffix pairs $(u,v)$ of ranks $x,y$ with $u\cap v=\varnothing$. For
$s=u\cup v$ use the key
\[
 \bigl(E\cap D,\ (R\setminus E)\setminus D,\ v,\ 1,\
           (\zeta(R,s)+o-\xi(E,u))\bmod M\bigr).
\]
\item On the right take $J$ arbitrary on the prefix and $T'\subseteq
D\setminus J$. Cross these with \emph{all} suffixes $v$. Use the key
\[
        \bigl(T',\ J\setminus D,\ v,\ \ind{|J|=B},\ \eta(J,v)\bigr).
\]
\end{itemize}
Group the right entries by key. For each left entry traverse just its
matching group. For every reported pair subtract
$X_{E,u}^{\mu}Y_{J,v}^{\nu}$ from the mixture at $(R\setminus J,J,s)$.

\begin{lemma}\label{lem:join}
For this address, reports over the two lists of offsets are in
bijection with the terms of Lemma~\ref{lem:mix} at all receivers.
\end{lemma}
\begin{proof}
A reported pair has $T'=D\setminus R$, so $J\cap D$ is contained in
$R$ and disjoint from $E$. Off $D$ the key forces $J$ to be exactly
the remainder of $R$ after removing $E$. Thus $I=R\setminus J$
has size $A$, is disjoint from $J$, and \eqref{eq:action} gives
$I_\lambda=E$. The matching suffix and residue give \eqref{eq:pass}.
Conversely a term fixes both entries, including $T'=E\cap D$. It
satisfies \eqref{eq:split}, and \eqref{eq:carry} selects exactly one
offset. Each list enumerates its own entries once.
\end{proof}

After these subtractions for every nonzero address, only address zero
remains. In particular, the output of this computation depends on
$L$ and the input tables alone. The matrix and $W$ will be chosen
solely to reduce cost.

\paragraph{Example of a correction.}
Even a perfect test for zero residuals would fail if applied to a
mixture before the subtractions. Here is a single product with small
parameters chosen to illustrate the arithmetic. The actual program
would use direct enumeration in this dimension.

Take four prefix positions and two suffix positions. Let
$I=\{1\}$, $J=\{2\}$ and $D=\{1,2,3\}$ for the sole nonzero
address. The orbit contains two rows, with left sets $I$ and
$E=\{3\}$. We will read the row with union $R=\{1,2\}$. Set
$A=B=x=y=1$ and let $u,v$ be the distinct singleton suffixes.
Take $s=u\cup v$ and the following entries, with $Z_{R,s}=7$.
\[
 \begin{array}{c|rr}
  &u&v\\\hline
 X_{I,\cdot}&2&6\\
 X_{E,\cdot}&4&3\\
 Y_{J,\cdot}&7&3
 \end{array}
\]
The two genuine sums are $2+3=5$ and $6+7=13$. Neither equals seven.

Use zero weights $W$, $L=5$, $M=16$ and moment $(0,0)$. By
\eqref{eq:shared} the entry at $s$ of the orbit product is
\[
        (T^2+T^4)T^3 + (T^1+T^3)T^2
                       = T^3+2T^5+T^7.
\]
The targets are $2$ and $7$. Their combined coefficient is one.
Indeed the donor term $4+3$ equals the full target, so even
its squared residual is zero. To find it, the left entry uses
$(E,R,u,v)$ with offset $5$. The first two fields of the key are
$\{3\}$ and $\varnothing$. The last is $(2+5-4)\bmod16=3$.
The right entry with $J=\{2\}$, $T'=\{3\}$ and suffix $v$ has that
same key. Subtracting its contribution leaves count zero as required.
The higher moments use the same match and subtract $4^\mu3^\nu$.

\section{Controlling the products, the lists and the reports}\label{sec:weights}

Three costs determine the choice of the matrix and the phases. Many
orbits mean many dense products. Large lists are expensive even if
they have no matches. Finally, small lists with a common key can give
a quadratic number of reports. We handle the first two by the
distribution of the Hamming weights of the flips and the last by
a second, data-dependent search.

\subsection{A single choice of columns}

\begin{lemma}\label{lem:matrix}
In $\cost(2^{m+t})$ time one can construct a binary matrix such that,
writing $j_\lambda=|D_\lambda|$, for all $u,v\ge0$
\begin{equation}\label{eq:matrix}
     \sum_{\lambda\ne0} u^{m-j_\lambda}v^{j_\lambda}
           \ \le\ (m+1)\,2^t\left(\frac{u+v}{2}\right)^m .
\end{equation}
\end{lemma}
\begin{proof}
Give a mask of size $j$ the integer score
$2^m j!(m-j)!$. The average over all $2^m$ masks is $(m+1)m!$,
since each of the $m+1$ sizes contributes equally. Start with zero
columns. When there are $s$ columns, try all $2^m$ choices of one
new column. For each choice add the scores of its xor with the
images of all $2^s$ old addresses, including zero and counting
repetitions. Take a minimizer. Translation by a fixed mask is a
permutation so the increase in total score on nonzero addresses is
at most $2^s(m+1)m!$. This proves a bound of $(2^t-1)(m+1)m!$
on that total. For each $j$, the number of nonzero addresses of
image size $j$ is therefore at most
$2^{t-m}(m+1)\binom mj$. Sum the resulting binomial bound. Enumeration
has the stated cost including factorials, matrix-vector products and
score comparisons. The scores and their sums use $O((m+t+2)^2)$ bits.
\end{proof}

\paragraph{Products and stationary reports.}
A row is fixed precisely when $D_\lambda\subseteq J$. There are
$3^{m-j_\lambda}$ such rows before rank restrictions. Summing over
nonzero addresses and using \eqref{eq:matrix} with $u=3,v=1$
gives a bound of $(m+1)2^{m+t}$ on fixed incidences. This pays
for all reports with $I_\lambda=I$, at a further factor of $H$.
We call these reports stationary.

The number of leaders times $2^t$ equals the number of fixed incidences
on the $R_0$ rows, now including the zero address. Indeed, for each
row, the addresses sending it to its leader are a translate of the
addresses fixing it. For each address the action permutes those rows,
so exactly one row per orbit is sent to the leader. Thus there are at
most
\begin{equation}\label{eq:leaders}
                   R_0/2^t + (m+1)2^m
\end{equation}
leaders. This estimate works for singular matrices and for $t=0$.

\subsection{The cost of forming the lists}

Use a positive vector $f=(f_1,f_2,f_3,f_4,f_5)$ and abbreviate
\[
  \wt(f)= f_1^A f_2^B f_3^C,\qquad
  \Lambda(f)=\frac{((f_1+f_2+f_3+f_4+f_5)/2)^m}{\wt(f)} .
\]
The following bounds are unchanged if all entries of a vector are
multiplied by the same positive factor. Choose $U,V>0$ and
$0<p<1$, $0<q<1/2$. Write $l=1-2q$, $p'=1-p$, and set
\begin{align}
  f_L&=(U,1,V,UV,1),\label{eq:tilts}\\
  f_M&=(lp^2,q,l(p')^2,lpp',lpp'+q).\notag
\end{align}
These are parameters for the proof. The algorithm need not evaluate
these vectors.

\begin{lemma}\label{lem:lists}
Over nonzero addresses, up to polynomial factors the left and right
list lengths are bounded respectively by
\[
           2^t H \Lambda(f_L),\qquad 2^t 2^d(5/2)^m .
\]
Before the residue test, the number of potential reports with both
ranks correct is at most $(m+1)2^t H \Lambda(f_M)$, counting a potential
report once across the two offsets.
\end{lemma}
\begin{proof}
For any fixed $D$ of size $j$, assign a left prefix entry $(E,R)$
the weight $U^{|E|}V^{m-|R|}$. This equals $\wt(f_L)$ for the
retained ranks. Off $D$ the possible pairs of bits of $(E,R)$ are
$(1,1),(0,1),(0,0)$, of weights $U,1,V$. On $D$ they are
$(1,0),(0,1)$, of weights $UV,1$. The total weight before imposing
ranks is $(U+1+V)^{m-j}(UV+1)^j$. Apply
\eqref{eq:matrix}, divide by $\wt(f_L)$ and multiply by $H$.
The right list has $2^{m-j}3^j 2^d$ entries by the choices of
$J,T'$ and the suffix. Apply \eqref{eq:matrix} again.

For the potential reports count rows $(I,J)$ with $|I|=|I_\lambda|=A$
and $|J|=B$. Give each position of $J$ weight $q$. Elsewhere give
weight $l$ times the two factors for the receiver and donor left
bits, each $p$ at a one and $p'$ at a zero. A row of the desired ranks
has weight $\wt(f_M)$, as both the receiver and donor have $C$
outside positions. Summing over all rows now gives
\[
           (lp^2+q+l(p')^2)^{m-j}(2lpp'+q)^j .
\]
These two bases are the sums of the first three and last two entries
of $f_M$. Another application of \eqref{eq:matrix}, division by the
common weight and multiplication by $H$ prove the claim.
\end{proof}

We also charge generating entries discarded by the rank tests. For each
$D$ the two prefix lists can be enumerated before filtering in
$\cost(3^m)$ time. For each $R$ enumerate the subsets of
$R\setminus D$ to complete $E$, and for each $J$ enumerate the
subsets of $D\setminus J$ to form $T'$. For the suffixes enumerate
$2^d$ masks, and on the layer $|s|=k$ enumerate its $2^k$ cuts before
testing $|u|=x$. Thus a further
\begin{equation}\label{eq:raw}
      \cost\left(2^t\bigg(3^m+2^d+\binom dk 2^k\bigg)\right)
\end{equation}
suffices, even if all these preparations are repeated at every
nonzero address. The cross products in Section~\ref{sec:join} use
the filtered left lists. A trie keyed by the displayed tuples gives
work polynomial in the key lengths per list entry and per report.

\subsection{Choosing the shifts without listing the matches}

Call a report moving if $I_\lambda\ne I$. There is no useful bound
on its probability of passing a congruence in terms of the input
entries alone. For instance, the three input tables in a query could
be identically zero. The shift will control the total number of
moving reports even in that case.

\begin{lemma}\label{lem:phase}
For the fixed list of $i$ primes one can deterministically choose
$W$ giving at most
\begin{equation}\label{eq:movement}
             (m+1)m^i\,2^t H \Lambda(f_M)/L
\end{equation}
moving reports. The search costs at most $i U_*$ evaluations of
a constant number of uncorrected dense mixtures and their sums,
plus $\cost(1+i U_*)$ work.
\end{lemma}
\begin{proof}
Fix the matrix, $t$ and $M$ of the final computation throughout this
search. Initially use modulus $L'=1$ and $W=0$. To append the next
prime $p_0$ to the product $L'$, try all $0\le a_0<p_0$ and use
\[
 W'=W+L'(a_0,a_0^2,\ldots,a_0^m).
\]
Score each trial by the sum of all mixtures at the eligible receivers
with $\mu=\nu=0$, using modulus $L'p_0$ in the keys. This includes
all addresses. It can be computed just by forming the products and
adding their readings at the two offsets. The terms from address
zero and the stationary reports are independent of $a_0$. Thus a
minimum score gives a minimum number of moving reports. There is
no need to subtract anything to choose $a_0$.

A moving term passing the new test must have passed the previous
test. For such a previous survivor let $c_0$ be the integer obtained
by dividing the old left side of the divisibility test
\eqref{eq:pass} by $L'$. The new condition is
\[
      c_0+\sum_{j=1}^m
       \bigl(\ind{j\in I_\lambda}-\ind{j\in I}\bigr)a_0^j
                         \equiv0\pmod{p_0}.
\]
At least one positive-degree coefficient is $1$ or $-1$. Over the
prime field this polynomial is nonzero of degree at most $m$ and has
at most $m$ roots, by factoring out a linear term for each distinct
root. This reasoning also permits $p_0\mid L'$. Hence a minimizing
trial leaves at most $m/p_0$ times the previous moving count.
Apply Lemma~\ref{lem:lists} to the initial count and multiply these
inequalities to obtain \eqref{eq:movement}. At $m=0$ there are no
moving terms. At $i=0$ take $m^0=1$.

The formulas for $W$ use only nonnegative integers of polynomial bit
length. Indeed $i\le J_*$, each factor has $O(h+w_0+1)$ bits, and
the highest power in an update has exponent $m$. All partial products
satisfy $2L'\le M$, so \eqref{eq:carry} remains valid at each score
evaluation.
\end{proof}

\section{Accounting for a whole split}\label{sec:account}

We collect the estimates before giving numerical parameters. Define
\begin{alignat}{2}
 D_0&=R_0 2^d,\qquad&
 F_1&=3^m 2^d,\notag\\
 F_2&=2^{m+d+k},&
 F_3&=2^m\binom dk 4^k,\label{eq:fees}\\
 F_4&=(5/2)^m 2^d K,&
 F_5&=\Lambda(f_L)H K,\qquad F_6=\Lambda(f_M)H.\notag
\end{alignat}
We use $D_0$ as the product cost with the residue factor $2^e$
removed. A longer address saves on the number of products but requires
more corrections. A single parameter $s_0$ balances these costs for
all depths $i$.

\begin{proposition}\label{prop:cost}
For any fixed split and prescribed ranks as in
Section~\ref{sec:cover}, let $\mathcal B\ge1$ and $s_0\ge0$ be
integers satisfying
\begin{equation}\label{eq:budget}
 \begin{aligned}
       F_1,F_2,F_3,\ D_0 2^{s_0}&\le\mathcal B,\\
                       F_4,F_5,F_6&\le\mathcal B 2^{s_0}.
 \end{aligned}
\end{equation}
Use $t=\max(0,e-s_0)$ at each depth. All certified counts for one
split can be computed in deterministic time $\cost(P^2\mathcal B)$.
\end{proposition}
\begin{proof}
First count the work for a moment at a specified modulus with phases
already chosen. Computing the matrix, scanning rows for leaders,
forming keys on the full arrays and delivering the results cost
$\cost(3^m2^d)$, since $t\le e\le d$ and $2^n\le 3^m2^d$.
By \eqref{eq:leaders} and \eqref{eq:oneproduct}, the dense products,
including their inputs, have total cost
\[
 \cost\bigl(D_0 2^{e-t}+2^{m+d+e}\bigr)
                    \ \le\ \cost(D_0 2^{s_0}+F_2).
\]
This bound applies also to every mixture score for choosing the phases,
with its ambient length held fixed.

The generation cost in \eqref{eq:raw} is $\cost(F_1+F_2+F_3)$ by
$t\le k\le d$. Stationary reports cost $\cost(2^{m+t} H)$, at most
$\cost(F_3)$ since $H\le\binom dk2^k$. When $t=0$ there is no
correction. Otherwise
\[
           2^t=2^e/2^{s_0}\le K/2^{s_0},\qquad
           2^t/L\le 1/2^{s_0}.
\]
By Lemmas~\ref{lem:lists} and~\ref{lem:phase}, both lists and all
moving reports together cost $\cost((F_4+F_5+F_6)/2^{s_0})$.
Here $m^i$ is polynomial because $i\le J_*$. Access to the right
groups and accumulation of the subtractions charge each record and
each match separately. This proves the $\cost(\mathcal B)$ bound for
a chosen phase vector and for a single score evaluation.

Recomputing the phase vector for the given prime list costs
$\cost(P\mathcal B)$ by Lemma~\ref{lem:phase}. Thus the same bound
holds for a full modular count, or any one of the six moments.
The outer search in Lemma~\ref{lem:sieve} tries $\cost(P)$ candidate
extensions in total, including the polynomial number of batches.
Scoring a candidate uses the corrected counts summed over the active
cells, which is a further $\cost(F_1)$ scan. Reading out certificates,
reconstructing earlier answers, cell filtering and accumulating the
output all fit the same bound. Even forming the prime pool from
scratch in each outer round fits by Lemma~\ref{lem:primes}.
In particular the two nested searches cost two factors of $P$.
\end{proof}

\paragraph{Bit sizes.}
Moduli and phases have the bounds in Sections~\ref{sec:sieve}
and~\ref{sec:weights}. Keys contain a constant number of masks,
residues and flags. Moments use powers of degree at most two.
A mixture before correction has at most $2^t K$ terms per cell, and
even summing over all cells adds only $O(n+1)$ bits. The same bound
with absolute values bounds every partial correction. Rank sums and
cyclic products have the bit bounds of Lemma~\ref{lem:ring}.
There are at most exponentially many masks, addresses and terms in
$n$ times polynomial factors in $n+\beta+2$. Adding with repetitions
across profiles and covers therefore preserves polynomial bit length.
The remaining integer formulas below use fixed-base powers with
exponents $O(n)$, binomials and divisions on polynomially many bits.
No array is indexed by an unrestricted weight.

\section{A rational certificate for the exponent}\label{sec:rates}

We give the full parameter choice and a way of checking the exponential
inequality using only small tables and integer powers. All terminating
decimals in the proof are exact. Let
\[
   \rho=280873494/10^8,\qquad \sigma=280873497/10^8,\qquad
   C_n=(n+1)^3.
\]
With the parameters below we will show
\begin{align}
   Q F_j &\le 4096 C_n \rho^n                 &&(1\le j\le3),\label{eq:single}\\
   Q^2 D_0 F_j &\le 4096 C_n^2 \rho^{2n}      &&(4\le j\le6).\label{eq:paired}
\end{align}
Using products $D_0F_j$ in the second line allows the balance to
depend on the profile. The algorithm uses
\begin{equation}\label{eq:algorithm}
 \mathcal B=\floor{4096 C_n\rho^n/Q}+1,\qquad
 s_0=\floor{\log_2\floor{\mathcal B/D_0}}.
\end{equation}
In particular $\mathcal B\ge F_1\ge D_0\ge1$ by $R_0\le3^m$.
Hence $D_0 2^{s_0}\le\mathcal B<2D_0 2^{s_0}$.
Equation~\eqref{eq:paired} gives $2D_0 F_j\le\mathcal B^2$ for
$j=4,5,6$ since $2\cdot4096\le4096^2$. This proves the second line
of \eqref{eq:budget}. All these choices use floors of rational
numbers and binary lengths of integers.

\subsection{Split parameters}

Use the first row of Table~\ref{tab:split} with $a+b\le n$ times
the right endpoint. This comparison selects row one at $n=0$.
For the three fractions $(\theta_1,\theta_2,\theta_3)$ in that row,
take
\begin{equation}\label{eq:mode}
      x=\floor{(a+1)\theta_1},\quad
      y=\floor{(b+1)\theta_2},\quad
      z=\floor{(c+1)\theta_3}.
\end{equation}
All are at most half their respective totals, since the fractions
are strictly less than $1/2$. These are modes of the three binomial
distributions with these success probabilities. For example, the
ratio of consecutive probabilities from $j$ to $j+1$ for the first
is $(a-j)\theta_1/((j+1)(1-\theta_1))$, which is at least one
exactly when $j+1\le(a+1)\theta_1$. Thus
\[
       \binom ax (1-\theta_1)^A\theta_1^x\ge 1/(a+1).
\]
The other two colors obey the corresponding inequalities.

\begin{table}[!p]
\centering
\caption{Right endpoints and fractions sent to the suffix.
Read down the first block, then down the second.}\label{tab:split}
\footnotesize
\renewcommand{\arraystretch}{.94}
\setlength{\tabcolsep}{4.0pt}
\begin{tabular}{@{}rrrrr@{\qquad}rrrrr@{}}
\toprule
Band & End & $\theta_1$ & $\theta_2$ & $\theta_3$ &
Band & End & $\theta_1$ & $\theta_2$ & $\theta_3$\\
\midrule
1 & $777/1181$ & $179/502$ & $134/551$ & $185/388$ & 56 & $1985/2983$ & $26/77$ & $157/621$ & $362/779$\\
2 & $1419/2147$ & $227/657$ & $1/4$ & $311/666$ & 57 & $2361/3548$ & $183/542$ & $179/708$ & $303/652$\\
3 & $1896/2863$ & $162/473$ & $99/394$ & $313/672$ & 58 & $2560/3847$ & $155/459$ & $158/625$ & $263/566$\\
4 & $1914/2887$ & $247/724$ & $145/576$ & $249/535$ & 59 & $1289/1937$ & $209/619$ & $112/443$ & $204/439$\\
5 & $1232/1857$ & $177/520$ & $158/627$ & $328/705$ & 60 & $2596/3901$ & $131/388$ & $179/708$ & $362/779$\\
6 & $2507/3777$ & $52/153$ & $175/694$ & $287/617$ & 61 & $1494/2245$ & $209/619$ & $157/621$ & $171/368$\\
7 & $1075/1619$ & $200/589$ & $28/111$ & $173/372$ & 62 & $2069/3109$ & $185/548$ & $89/352$ & $362/779$\\
8 & $1685/2537$ & $248/731$ & $161/638$ & $359/772$ & 63 & $1705/2562$ & $53/157$ & $200/791$ & $362/779$\\
9 & $2258/3399$ & $176/519$ & $185/733$ & $126/271$ & 64 & $2481/3728$ & $184/545$ & $179/708$ & $217/467$\\
10 & $2572/3871$ & $121/357$ & $155/614$ & $305/656$ & 65 & $577/867$ & $187/554$ & $177/700$ & $79/170$\\
11 & $1757/2644$ & $269/794$ & $76/301$ & $53/114$ & 66 & $2326/3495$ & $80/237$ & $133/526$ & $329/708$\\
12 & $537/808$ & $188/555$ & $177/701$ & $291/626$ & 67 & $2149/3229$ & $133/394$ & $89/352$ & $204/439$\\
13 & $1778/2675$ & $43/127$ & $173/685$ & $331/712$ & 68 & $2559/3845$ & $161/477$ & $199/787$ & $362/779$\\
14 & $2177/3275$ & $194/573$ & $124/491$ & $152/327$ & 69 & $794/1193$ & $213/631$ & $89/352$ & $263/566$\\
15 & $1531/2303$ & $196/579$ & $74/293$ & $350/753$ & 70 & $1001/1504$ & $215/637$ & $199/787$ & $296/637$\\
16 & $966/1453$ & $200/591$ & $170/673$ & $185/398$ & 71 & $404/607$ & $161/477$ & $133/526$ & $171/368$\\
17 & $2347/3530$ & $112/331$ & $121/479$ & $317/682$ & 72 & $2446/3675$ & $215/637$ & $133/526$ & $171/368$\\
18 & $1135/1707$ & $157/464$ & $97/384$ & $343/738$ & 73 & $1646/2473$ & $163/483$ & $22/87$ & $125/269$\\
19 & $1800/2707$ & $206/609$ & $191/756$ & $350/753$ & 74 & $1662/2497$ & $136/403$ & $22/87$ & $296/637$\\
20 & $2356/3543$ & $23/68$ & $143/566$ & $33/71$ & 75 & $1049/1576$ & $247/732$ & $175/692$ & $329/708$\\
21 & $133/200$ & $209/618$ & $166/657$ & $317/682$ & 76 & $2331/3502$ & $244/723$ & $199/787$ & $263/566$\\
22 & $2567/3860$ & $209/618$ & $95/376$ & $343/738$ & 77 & $2357/3541$ & $55/163$ & $197/779$ & $296/637$\\
23 & $137/206$ & $187/553$ & $71/281$ & $343/738$ & 78 & $2168/3257$ & $82/243$ & $22/87$ & $46/99$\\
24 & $2500/3759$ & $118/349$ & $47/186$ & $343/738$ & 79 & $1975/2967$ & $111/329$ & $109/431$ & $125/269$\\
25 & $1829/2750$ & $165/488$ & $118/467$ & $277/596$ & 80 & $2445/3673$ & $194/575$ & $131/518$ & $309/665$\\
26 & $2564/3855$ & $237/701$ & $47/186$ & $145/312$ & 81 & $1352/2031$ & $195/578$ & $196/775$ & $309/665$\\
27 & $1009/1517$ & $215/636$ & $187/740$ & $323/695$ & 82 & $1143/1717$ & $167/495$ & $131/518$ & $355/764$\\
28 & $1166/1753$ & $166/491$ & $165/653$ & $349/751$ & 83 & $464/697$ & $141/418$ & $65/257$ & $125/269$\\
29 & $1031/1550$ & $217/642$ & $163/645$ & $244/525$ & 84 & $1651/2480$ & $254/753$ & $65/257$ & $355/764$\\
30 & $1786/2685$ & $145/429$ & $93/368$ & $257/553$ & 85 & $1681/2525$ & $253/750$ & $87/344$ & $289/622$\\
31 & $1653/2485$ & $73/216$ & $162/641$ & $145/312$ & 86 & $2203/3309$ & $113/335$ & $152/601$ & $335/721$\\
32 & $455/684$ & $195/577$ & $162/641$ & $257/553$ & 87 & $2249/3378$ & $142/421$ & $65/257$ & $243/523$\\
33 & $153/230$ & $268/793$ & $116/459$ & $257/553$ & 88 & $2556/3839$ & $144/427$ & $43/170$ & $46/99$\\
34 & $463/696$ & $271/802$ & $23/91$ & $178/383$ & 89 & $524/787$ & $204/605$ & $171/676$ & $309/665$\\
35 & $2490/3743$ & $74/219$ & $23/91$ & $145/312$ & 90 & $2154/3235$ & $175/519$ & $150/593$ & $263/566$\\
36 & $2510/3773$ & $174/515$ & $183/724$ & $178/383$ & 91 & $1110/1667$ & $265/786$ & $64/253$ & $309/665$\\
37 & $2530/3803$ & $173/512$ & $23/91$ & $191/411$ & 92 & $2298/3451$ & $206/611$ & $171/676$ & $243/523$\\
38 & $956/1437$ & $223/660$ & $23/91$ & $369/794$ & 93 & $1493/2242$ & $208/617$ & $149/589$ & $348/749$\\
39 & $2087/3137$ & $25/74$ & $137/542$ & $257/553$ & 94 & $2498/3751$ & $271/804$ & $127/502$ & $243/523$\\
40 & $2264/3403$ & $25/74$ & $160/633$ & $112/241$ & 95 & $329/494$ & $91/270$ & $169/668$ & $256/551$\\
41 & $2606/3917$ & $149/441$ & $23/91$ & $362/779$ & 96 & $2447/3674$ & $249/739$ & $146/577$ & $335/721$\\
42 & $1805/2713$ & $253/749$ & $68/269$ & $257/553$ & 97 & $1129/1695$ & $94/279$ & $146/577$ & $348/749$\\
43 & $1157/1739$ & $251/743$ & $137/542$ & $79/170$ & 98 & $824/1237$ & $127/377$ & $187/739$ & $361/777$\\
44 & $2497/3753$ & $203/601$ & $68/269$ & $257/553$ & 99 & $2311/3469$ & $225/668$ & $145/573$ & $282/607$\\
45 & $2179/3275$ & $201/595$ & $183/724$ & $79/170$ & 100 & $1076/1615$ & $163/484$ & $62/245$ & $59/127$\\
46 & $1857/2791$ & $227/672$ & $114/451$ & $204/439$ & 101 & $667/1001$ & $135/401$ & $143/565$ & $361/777$\\
47 & $340/511$ & $128/379$ & $203/803$ & $112/241$ & 102 & $1872/2809$ & $246/731$ & $201/794$ & $282/607$\\
48 & $1883/2830$ & $128/379$ & $158/625$ & $191/411$ & 103 & $1849/2774$ & $217/645$ & $20/79$ & $59/127$\\
49 & $517/777$ & $229/678$ & $159/629$ & $79/170$ & 104 & $2/3$ & $262/779$ & $20/79$ & $355/764$\\
50 & $2255/3389$ & $230/681$ & $68/269$ & $191/411$ & 105 & $2436/3653$ & $119/354$ & $59/233$ & $348/749$\\
51 & $873/1312$ & $257/761$ & $158/625$ & $191/411$ & 106 & $1555/2331$ & $207/616$ & $119/470$ & $303/652$\\
52 & $2460/3697$ & $180/533$ & $203/803$ & $362/779$ & 107 & $851/1275$ & $226/673$ & $179/707$ & $179/385$\\
53 & $2476/3721$ & $180/533$ & $158/625$ & $329/708$ & 108 & $1648/2467$ & $152/453$ & $142/561$ & $248/533$\\
54 & $356/535$ & $103/305$ & $158/625$ & $204/439$ & 109 & $1731/2587$ & $265/791$ & $165/652$ & $307/659$\\
55 & $1613/2424$ & $232/687$ & $158/625$ & $329/708$ & 110 & $1$ & $1/3$ & $199/786$ & $339/724$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Bounding the six expressions by products}

For a vector $v$ of six positive numbers use
\[
       [v]=v_1^A v_2^B v_3^C v_4^x v_5^y v_6^z .
\]
Products of vectors below are coordinatewise. Write $(u\mid v)$ for
$(u,u,u,v,v,v)$. Define the following vectors, with the first three
coordinates before the vertical bar.
\begin{align*}
 \mathcal Q(\delta)
  &=\left(\frac{1-\theta_j}{1-\delta}\ (j=1,2,3)
         \ \bigg|\ \frac{\theta_j}{\delta}\ (j=1,2,3)\right),\\
 \mathcal D(\tau)
  &=\left(\frac{2}{1-\tau},\frac1\tau,\frac{2}{1-\tau}
                       \ \bigg|\ 2,2,2\right),\\
 \mathcal H(\xi,\eta)
  &=\left(1,1,1\ \bigg|\ \frac1\xi,\frac1\eta,\frac1{1-\xi-\eta}\right),\\
 \mathcal K(\kappa)
  &=\left(1,1,1\ \bigg|\ \frac1\kappa,\frac1{1-\kappa},1\right),\\
 \mathcal V(f)
  &=\left(\frac{\sum_i f_i}{2f_j}\ (j=1,2,3)\ \bigg|\ 1,1,1\right).
\end{align*}
The arguments are strictly between zero and one with $\xi+\eta<1$.
The modal inequalities and
$\binom nd(1-\delta)^m\delta^d\le1$ give
$Q\le C_n[\mathcal Q(\delta)]$. Also
\[
 D_0\le[\mathcal D(\tau)],\quad H\le[\mathcal H(\xi,\eta)],
 \quad K\le[\mathcal K(\kappa)],\quad
 \Lambda(f)=[\mathcal V(f)] .
\]
These follow by taking single terms in binomial or multinomial
expansions of one.
For instance $H=d!/(x!y!z!)$. For $D_0$, use
$\binom mB(1-\tau)^{A+C}\tau^B\le1$ and
$R_0=\binom mB2^{A+C}$.

Let $p_j=1$ for $j\le3$ and $p_j=2$ otherwise. The following vectors
bound the left sides of \eqref{eq:single} and \eqref{eq:paired} by
$C_n^{p_j}[v^{(j)}]$.
\begin{align*}
 v^{(1)}&=\mathcal Q(.27)\,(3\mid 2),\\
 v^{(2)}&=\mathcal Q(.30)\,(2,2,2\mid 4,4,2),\\
 v^{(3)}&=\mathcal Q(.33)\,(2,2,2\mid 4/.72,4/.72,1/.28),\\
 v^{(4)}&=\mathcal Q(.30)^2\,\mathcal D(.5)\,(5/2\mid 2)\,\mathcal K(.5),\\
 v^{(5)}&=\mathcal Q(\delta)^2\,\mathcal D(\tau)
          \mathcal V(f_L)\,\mathcal H(\xi,\eta)\,\mathcal K(\kappa),\\
 v^{(6)}&=\mathcal Q(\delta)^2\,\mathcal D(\tau)
          \mathcal V(f_M)\,\mathcal H(\xi,\eta).
\end{align*}
For the third line use $\binom dk(.72)^k(.28)^z\le1$.
The last two lines use different auxiliary parameters, specified next.
Their role is to bound integer products, so their derivation does not
have to be optimal.

\paragraph{Reproducing the rational weights.}
Let $\langle v\rangle$ denote rounding to the nearest millionth,
with a tie rounded up. For a band with endpoints $\ell,h'$ take
three reference values
\[
   t_L=\langle h'/2\rangle,\qquad
   t_M=t_S=\langle \ell/2\rangle .
\]
In the first band replace $t_M,t_S$ by $.325467,.311031$.
In the last band replace $t_L$ by $.336754$.
For a reference value $t$ define
\begin{align*}
 (x',y',z')&=(\theta_1t,\theta_2t,\theta_3(1-2t)),\\
 (A',B',C')&=(t-x',t-y',1-2t-z'),\\
 d'&=x'+y'+z',\qquad m'=1-d',\qquad k'=x'+y'.
\end{align*}
These are fractions for the calculation of weights only. The actual
integral ranks always follow \eqref{eq:mode}.

For $v^{(5)}$ use $t_L$, and for $v^{(6)}$ use $t_M$. In each case set
\[
 \delta=\langle d'\rangle,\quad \tau=2\langle B'/(2m')\rangle,\quad
 \xi=\langle x'/d'\rangle,\quad \eta=\langle y'/d'\rangle .
\]
In the fifth vector use $\kappa=\langle x'/k'\rangle$. To get
$U$ in \eqref{eq:tilts} round the positive root of
\[
       (m'-A')r^2+(m'+C'-3A')r-2A'=0.
\]
For $V$ interchange $A'$ and $C'$ in this rule. The leading
coefficient is positive and the constant term is negative. Thus
testing signs at the two half steps certifies each rounding by
rational arithmetic. In the sixth vector take
$p=\langle A'/(A'+C')\rangle$ and $q=\tau/2$. The reference $t_S$
will be used for the storage bound.

\subsection{The finite checks}

For each vector use three caps $g_1,g_2,g_3$. The first four triples
are independent of the band, respectively
\[
 (2.70,2.75,2.75),\quad (2.60,2.50,2.20),\quad
 (2.90,2.70,2.77),\quad (9.40,5.70,7.50).
\]
For each of the last two vectors take $g_i$ to be the smallest
positive multiple of $10^{-6}$ satisfying \eqref{eq:axis} below.
This can be found by binary search up to $16$. In all six cases
perform the following checks.

\begin{enumerate}
\item Each coordinate is at least one and $0<g_i\le16$. For
$\theta_i=u_i/d_i$, check the strict inequality
\begin{equation}\label{eq:axis}
                  v_i^{d_i-u_i}v_{i+3}^{u_i}<g_i^{d_i}
                  \qquad (i=1,2,3).
\end{equation}
\item For each of the two band endpoints $u/d'$ (the left one is
the preceding right endpoint or zero), check
\begin{equation}\label{eq:end}
   \bigl(\max(g_1,g_2)g_2\bigr)^u\,(g_3^2)^{d'-u}
                     < \rho^{2p_j d'} .
\end{equation}
\end{enumerate}
For completeness, the following is pseudocode to reproduce all the
comparisons in \eqref{eq:axis} and \eqref{eq:end}. Every multiplication
of fractions can be kept as a pair of integers. The predicate
$\operatorname{less}(a/b,c/d)$ compares $ad$ with $bc$ for positive
denominators.
\begin{quote}\small
\begin{tabbing}
\qquad\=\qquad\=\qquad\=\qquad\=\kill
$\mathrm{lo}\gets 0/1$\\
for each band in Table~\ref{tab:split} with endpoint $\mathrm{hi}$ do\\
\>form $f_L,f_M$ by \eqref{eq:tilts}\\
\>for $j=1,\dots,6$ do\\
\>\>construct $v^{(j)}$ and compute its caps for this band\\
\>\>check $\min_i v_i\ge 1$, $\min_i g_i>0$ and $\max_i g_i\le16$\\
\>\>for $i=1,2,3$ with $\theta_i=u/d'$ do\\
\>\>\>check $\operatorname{less}(v_i^{d'-u}v_{i+3}^u,g_i^{d'})$\\
\>\>for $u/d'$ in $(\mathrm{lo},\mathrm{hi})$ do\\
\>\>\>check $\operatorname{less}((\max(g_1,g_2)g_2)^u g_3^{2(d'-u)},\rho^{2p_jd'})$\\
\>$\mathrm{lo}\gets\mathrm{hi}$
\end{tabbing}
\end{quote}
All 1980 color comparisons and 1320 endpoint comparisons hold. They
are checked by integer reduction in the Lean proof. They can also
be checked independently with the supplied rational arithmetic
script. Numerical optimization was used to find parameters. The
rational choices and the strict checks suffice to verify them.

\begin{lemma}\label{lem:cap}
Equations \eqref{eq:single} and \eqref{eq:paired} hold for all profiles.
\end{lemma}
\begin{proof}
For color one, \eqref{eq:mode} gives $d_1 x\le u_1(a+1)$ and
$d_1 A\le(d_1-u_1)(a+1)$. Since both corresponding coordinates
are at least one, \eqref{eq:axis} gives
\[
                v_1^A v_4^x\le g_1^{a+1}\le16g_1^a .
\]
The three colors together yield $[v]\le4096g_1^ag_2^bg_3^c$.
Since $a\le b$,
\[
            (g_1^ag_2^bg_3^c)^2
          \le \bigl(\max(g_1,g_2)g_2\bigr)^{a+b}
                                (g_3^2)^c.
\]
For $n>0$ take the $n$th root of the right side. It is monotone
as a function of $(a+b)/n$ in either direction depending on which
base is larger. Thus \eqref{eq:end} bounds it by $\rho^{2p_j}$.
For $n=0$ the empty product is one. Applying the vector bounds
proves both claims.
\end{proof}

\begin{proof}[Time bound in Theorem~\ref{thm:main}]
Lemma~\ref{lem:cap} makes \eqref{eq:algorithm} satisfy
\eqref{eq:budget}. By Lemma~\ref{lem:cover} and
Proposition~\ref{prop:cost}, each profile, including its cover, costs
$\cost(Q\mathcal B P^2)$. We have $Q\le 2^n\le \rho^n$, hence
$Q\mathcal B\le8192 C_n \rho^n$. Finally
\begin{equation}\label{eq:power}
               4\cdot 280873494^{4096\cdot32768}
                      < 280873497^{4096\cdot32768}.
\end{equation}
For a shorter integer check use
$1000043\cdot280873494^{4096}<10^6\cdot280873497^{4096}$
and $4\cdot(10^6)^{32768}<1000043^{32768}$. By \eqref{eq:seeds},
$67108864h\le r\le k\le d\le n/2$, so
$(4096\cdot32768)h\le n$. It follows that
$P^2\rho^n=4^h\rho^n\le\sigma^n$. The $O((n+1)^2)$ profiles and
two orientations give the exact test \eqref{eq:eq}, since they cover
every witness and all accumulated counts are certified.
Lemma~\ref{lem:refine} finishes the computation of the minima.
The input and output scans fit the bound. Storage can retain even
all records allocated during the computation within the same bound
up to polynomial factors, as detailed next. Section~\ref{sec:peak}
sharpens the storage analysis by using a serial schedule. In particular
$10\cdot280873497<29\cdot10^8$ gives a strict improvement on base
$2.9$.
\end{proof}

\section{Formalization and machine model}\label{sec:machine}

The accompanying Lean~4 development proves
\lean{MSSC.min_sum_subset_convolution}. The formal statement specifies
the problem, a small first-order machine, and the bound independently
of the construction in the proof. We summarize the connection here.

\paragraph{Problem and data.}
The public theorem quantifies directly over integer lists $f,g$ of
length $2^n$. The input to this program consists of the two lists alone.
Its output is the list $h$ in increasing mask order. For each index $S$
the predicate \lean{Convolution} requires attainment and a lower bound
against all indices $T\le S$ whose bitwise intersection with $S$ is $T$.
The second index is $S-T$, since no subtraction needs a borrow.

The initial pass \lean{Header.prepare} recovers $n$ by taking the
binary logarithm of the first length. It computes the largest absolute
value $m$ in both lists by taking a maximum of $v$, $-v$ and the
answer on the tail at each entry $v$, starting at zero. The least
valid precision is zero if $m=0$ and $\floor{\log_2 m}+1$ otherwise.
The program writes these two sizes and keeps the input lists.
Theorem \lean{Header.runs} bounds this preprocessing by
$512(n+\beta+2)(2^n+1)$ work units, with the allocation charge below.
The computed precision is at most $\beta$. The other programs may
also be run with the sizes supplied, as in the precision bounds.

Inside the proof a set is a Boolean list with the first coordinate
most significant. The relation \lean{Cut} builds disjoint unions by
prepending one of the three colorings at a time. Theorem
\lean{Exact.lists} converts the internal specification to the public one,
using both directions of the correspondence between cuts and submasks.
The mathematical tables have default zero at invalid lengths.
Theorem \lean{Input.list_model} represents every valid pair of lists by
these tables. The program generates all membership vectors, zips them with the input
lists, builds the dictionaries, solves the instance, and reads out
the values in order.

\paragraph{Work.}
The data constructors are flags, nonnegative and signed integers,
pairs, empty lists, list cells, and nodes with a label and two children.
A program is a fixed finite tree of instructions, pairing, sequencing,
branching, list traversal, counted iteration and recursion. Recursion
first computes a list of child inputs, recursively processes all of
them, and then combines their results with the parent input.
The judgment \lean{Time} adds the costs of the calls actually made,
counts each control link, and charges $\bit(j)$ for a loop step at
index $j$. An instruction costs one unit for dispatch and an additional
charge as follows.
\begin{itemize}
\item Reading a field or copying a reference, using a fixed literal,
and forming a list cell have constant charge. Integer conversions
and bit size have a bit-length charge. Addition, subtraction,
comparison, minimum and maximum charge the sum of the operand bit
lengths. Multiplication, Euclidean division and remainder charge
the product of the two bit lengths. Multiplication or Euclidean
division by $2^d$ has a separate shift instruction with charge
$\bit(|x|)+d+2$ on value $x$ and nonnegative distance $d$.
\item A length scan charges the list length plus one. A range of length
$l$ charges $(l+1)\bit(l)$. Zip charges the first length plus one
and stops when either list ends. Concatenating lists charges their
total length plus the number of lists. Traversal counts the body
separately at every position, including repetitions.
\item A key has width equal to the sum of the bit lengths of its integer
fields plus one per remaining constructor. Equality charges both
widths. The injective self-delimiting code uses at most five bits
per unit of width. Lookup in a binary trie charges the key width.
Grouping entries charges the sum of key widths plus the list length.
Signed accumulation on a list of length $l$ with maximum input bit
length $b_0$ charges, for each update with key width $u$,
$u+b_0+\bit(l)$. This allows for the largest possible partial
sum even in the presence of cancellation.
\end{itemize}
The definitions of lookup, insertion, grouping and accumulation use
actual tries. They include defaults, path copying and the order
within equal-key lists. Costs for a group traversal are paid again
each time it is used. No table operation performs a search over
unknown functions.

\paragraph{Uniformity and the theorem.}
Internally the proof uses a typed work judgment. A family of instances
is used to state invariants and costs. The machine receives just the
specified data for a member of the family. Each rule builds a fixed
program, with the same program used for every iteration or child.
For recursion the proof bounds the total budget of the children
and both local programs by the parent's budget, with a positive
decrease. Each \lean{Work} structure contains a finite program
on first-order data. Its field \lean{realized} proves a single polynomial
overhead bound for that program on the entire family. In particular the mathematical tables
in the proof are related to their implementations by the result
of lookup at every key.

After preprocessing, \lean{MSSC.algorithm} uses direct enumeration for $n\le16$.
For each output it scans all its cuts, comparing the sums after adding
$2^\beta$ to each operand. This shift preserves order and permits a
nonnegative score. The number of cuts over all outputs is exactly
$\sum_{S\subseteq[n]}2^{|S|}=3^n$, bounded by a constant on that branch.
The main construction applies in every dimension. The declaration
\lean{algorithm_correct} proves the guarantee given the sizes. Theorem
\lean{Header.verified} includes the initial pass in \lean{Header.values}.

More precisely, this theorem gives one program and one natural
number $d_0$ such that for every input there are an exact output
and a work budget $T_0$ with
\[
 T_0+2^n(n+\beta+2)^3
     \le (n+\beta+2)^{d_0}\bigl(\floor{\sigma^n}+1\bigr).
\]
Here the extra term is a sequential input and output allowance.
Every time derivation for the same execution gives the same output.
For every fuel value at least $T_0$ the reference evaluator succeeds
and returns it. Fuel limits depth in this evaluator. The work judgment
sums over siblings as well as ancestors.

\paragraph{Space and simulation.}
The second meter \lean{Space} budgets cumulative allocation, including
a control and tuple allowance of 12 units per link and
$12\bit(j)$ per loop step. Fresh records cost one unit each plus
the bit lengths of their integer contents. A reachable record may
be reused, and the program holds its literals. The allocation proof
covers the intermediate trie updates as well as the result. Theorem
\lean{Run.space} gives an allocation budget of $32T_0$ in this model.
In particular one can retain old records and still bound peak allocation.

For the bit implementation, use sequentially assigned addresses
for records with a constant number of pointers each. With the input,
program and the above budget, $O(n+\log(\beta+2)+1)$ bits suffice per
pointer, with a fixed constant depending on the program. A stack
implements the control links. Counters, traversal, generating key
strings and copying paths take polynomial overhead in the address
length per charged unit. Binary addition, subtraction and comparison
take linear work and space in the combined bit length. Schoolbook
multiplication costs the product of the two lengths. For division,
compare lengths first, then use at most the dividend length in
quotient steps, each linear in the divisor length. Adjusting
signs for Euclidean remainders takes at most one more linear pass.
Shifts can scan the operand and the added or discarded positions.
All these operations can reuse linear scratch storage.
The scratch space can be reused after an instruction. Batch
accumulation can first scan to bound the operand lengths and then
copy one path per update. Thus the bit-level simulation, including
temporary storage and reading and writing the arrays, preserves the
work and cumulative allocation bounds up to polynomial factors.
Section~\ref{sec:extensions} accounts for reuse in peak storage.
The simulation is an interpretation of the formal meters. The Lean
statement measures work and allocation directly on the record machine.

\paragraph{Proof organization.}
The main interfaces, within the namespace \lean{MSSC}, are listed in
Table~\ref{tab:lean}. The solution uses only the Lean distribution.
The finite inequalities are checked by kernel reduction on natural
numbers and the inductive proofs handle arbitrary $n$ and $\beta$.

\begin{table}[!htbp]
\centering
\caption{Selected declarations in the formal proof.}\label{tab:lean}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Part of the argument & Declarations\\
\midrule
Conversion and bit refinement & \lean{Input.arrays}, \lean{Input.correct}\\
Equality decision & \lean{Query.result_nonzero}, \lean{query_work}\\
Cover and its cost & \lean{Profile.dispatch}, \lean{Profile.masks_bound}\\
Prime search and certification & \lean{Chart.half}, \lean{Chart.recovered}\\
Cyclic multiplication & \lean{Shifts.decode_rebuild}, \lean{cyclic_work}\\
Dense product & \lean{ranked_work}, \lean{Frame.probe_pair}\\
Sharing and reporting & \lean{matrix_moment}, \lean{Probe.report_sum}\\
Phase selection and total cost & \lean{Frame.weigh_bound}, \lean{Frame.bill_bound}\\
Exponential estimate & \lean{Profile.total_bound}, \lean{scan_strict}\\
Machine & \lean{Work.realized}, \lean{Run.computes}, \lean{Run.space}\\
Sequential recursion & \lean{Halves.solved}, \lean{stream_correct}\\
Streaming & \lean{Flow.retained}, \lean{Provided.flowReadout}\\
Serial reuse & \lean{Profile.chart_peak}, \lean{peak_correct}\\
Independent passes & \lean{Reserve.invariant}, \lean{batched_correct}\\
Tie breaking & \lean{Witness.decode}, \lean{witness_correct}\\
Combined bounds & \lean{Header.streamed}, \lean{batched_witness_correct}\\
Precision & \lean{Wide.individual}, \lean{quadratic_witness_correct}\\
Blocks & \lean{Chunks.levels}, \lean{block_witness_correct}\\
Digits & \lean{Heavy.price_bound}, \lean{digit_witness_correct}\\
Quasilinear precision & \lean{Heavy.absorb}, \lean{linear_correct}\\
Linear precision & \lean{Pivot.selector}, \lean{precision_correct}\\
Additive term & \lean{Ultra.singly}, \lean{additive_correct}\\
Adjustable split & \lean{Tuned.evaluates}, \lean{Trade.correct}\\
\bottomrule
\end{tabular}
\end{table}

\section{Reusing storage}\label{sec:extensions}

We first give a simple tradeoff using the preceding algorithm as a
black box. We then show how to stream a single split, use this to
finish Theorem~\ref{thm:main}, and divide the cuts among independent
passes to obtain Theorem~\ref{thm:space}.

\subsection{A sequential recursion}\label{sec:sequential}

\begin{proposition}
The time and allocation bounds of Sections~\ref{sec:rates}
and~\ref{sec:machine} imply a worst-case time bound of
$\cost(2.870244^n)$ with $\cost(2^n)$ peak space.
\end{proposition}
\begin{proof}
Write $m=\floor{149n/222}$ and $d=n-m$. Separate the $d$ most
significant bits, one at a time. At a node on $j>m$ bits split each
array into consecutive halves $f_0,f_1$ and $g_0,g_1$ according to the
most significant remaining bit. Calling the procedure recursively on
$j-1$ bits, compute in succession
\[
          u=f_0\star g_0,\qquad v=f_1\star g_0,\qquad w=f_0\star g_1,
\]
where $\star$ is min-sum subset convolution. Return $u$ followed by
$\min(v,w)$ pointwise. For an output missing this bit both parts must
omit it. For an output containing it exactly one of the parts has
the bit. These three exhaustive cases prove correctness by induction
from the main program at $j=m$. At every boundary the inputs
still have magnitude below $2^\beta$ and the outputs have magnitude
below $2^{\beta+1}$ because each output is an attained sum.

At a node on $j$ bits charge $128\cdot2^j(j+2)^2(\beta+1)$ units for local
work and the same for space. This allowance covers the header and
loop control, the scans to split or copy the inputs, the three returned
half arrays, comparisons and assembly of the output, and I/O.
At leaves it includes conversion to and from flat machine records.
Each of these operations uses a constant number of passes on flat
arrays, with $O(j+1)$-bit indices and $O(\beta+1)$-bit data.
The calculation of the split depth uses polynomial work on the
header, covered by the root charge. The header need only store
$\beta$ in binary.
Use a separate workspace for a child, copy out the returned integers
and release that workspace before the next call. No part of a retained
answer points to an internal dictionary or the scratch space of a
previous call.

At depth $i$ there are $3^i$ nodes and $2^{n-i}$ entries per array.
Their total per-level cost, up to polynomial factors, is
$3^i 2^{n-i}\le 3^d 2^m$. The peak storage for the local data is
bounded by the sum along one active path, $\cost(2^n)$. At the leaves
count all $3^d$ calls for time but only one for space. Consequently the
bounds for the whole computation are
\begin{equation}\label{eq:stages}
  \cost(3^d\sigma^m)\ \text{time},\qquad
  \cost(2^n+\sigma^m)\ \text{space}.
\end{equation}
Here $\sigma=280873497/10^8>2$. Both costs include preprocessing
at every call.

The exact checks needed to finish are
\[
  280873497^{149}<2^{222}(10^8)^{149},
  \qquad
  3^{73}\,280873497^{149}(10^6)^{222}
        <2870244^{222}(10^8)^{149}.
\]
The first gives $\sigma^m\le 2^n$. For the second, put
$\gamma=2870244/10^6$ and $r=149n-222m$, so $0\le r<222$ and
$222d=73n+r$. Then
\[
 (3^d\sigma^m)^{222}
       =(3^{73}\sigma^{149})^n(3/\sigma)^r
       \le \gamma^{222n}\,2^{222}.
\]
This works at $n=0$ as well.
\end{proof}

The formal relation \lean{Stages} accepts a schedule at a leaf,
charging both meters of Section~\ref{sec:streamsplit} plus the displayed
local allowance. Here the schedule is just a single local program.
At a split the relation adds work
and takes the maximum of the child space bounds before adding the
local allowances. The theorem \lean{MSSC.low_space_convolution}
gives work at most $(n+\beta+2)^e(\floor{\gamma^n}+1)$ and space at
most $(n+\beta+2)^e 2^n$ for a single exponent $e$. It also proves
agreement with the evaluator \lean{stream} at sufficient fuel.

\subsection{Streaming a single split}\label{sec:streamsplit}

We can compute many more terms than we store. In the notation of
Proposition~\ref{prop:cost}, $R_0$ counts the rows with $|J|=B$.
Let $R_1$ count those with the left rank correct as well. Define
\[
 R_1=\binom m{A+B}\binom{A+B}A,\qquad
 S_0=\max\left\{R_0 2^k,\ R_0\binom dy,\ R_1\binom dk\right\}.
\]
The three terms of $S_0$ pay for testing leaders, preparing the
right lists and retaining the requested cells. For an integer
$u\ge0$ controlling the work per unit of storage put
\begin{equation}\label{eq:room}
 \mathcal S=3^m+2^{m+d+k}+S_0+3^d+
                  \floor{\mathcal B/(u+1)}+1 .
\end{equation}

\begin{lemma}\label{lem:streamsplit}
There is a version of Proposition~\ref{prop:cost} with peak storage
$\cost(P^2\mathcal S)$ and work $\cost((u+1)P^2\mathcal S)$.
\end{lemma}
\begin{proof}
First consider a single moment before the searches. The work bounds
of Proposition~\ref{prop:cost} apply since we perform the same
enumerations or subsets of them, including the coefficient readings
described below. In particular $\mathcal B\le (u+1)\mathcal S$.

Filter the rows by $|J|=B$ before testing the $2^t$ translations
to find leaders. This gives the same selected leaders since the right
set never changes. The matrix search and the scan for leaders use
$\cost(2^{m+t}+3^m+R_0 2^t)$ space even if we retain all intermediate
data. This fits $\cost(\mathcal S)$ because $t\le k\le d$.

Compute one leader's product at a time. Inspect the $2^t$ addresses
and $2^d$ suffixes in all combinations. Only for a translated row
of left rank $A$ and a suffix of rank $k$, send the reading to a
dictionary keyed by row and suffix. Use separate runs for the two
offsets. Release the product after sending the readings. Each product
still pays the full cost of \eqref{eq:oneproduct}. Its temporary
space fits $\cost(2^{d+k})$.

Even if the address map has a kernel, the number of retained readings
per offset is at most
\[
    \binom dk\bigl(R_1+(m+1)2^{m+t}\bigr)\le(m+2)\mathcal S.
\]
Indeed, for each required row count addresses taking its leader to
that row. This is the number of addresses fixing the row by translation
of the address set. The zero address contributes $R_1$ in total.
All other incidences fit the stationary bound preceding
\eqref{eq:leaders}, even without any rank restriction. Thus we can
keep the repetitions. All readings at a key agree by
Lemma~\ref{lem:mix}, so take the first one. The same procedure gives
the uncorrected scores used to choose phases.

For corrections, keep one running signed sum per required key.
Every report goes to such a key by Lemma~\ref{lem:join}. Process one
nonzero address at a time. Prepare the prefix lists and the list of
suffix cuts in space $\cost(3^m+3^d)$. Before making the right list
product, keep only pairs $(J,T')$ with $|J|=B$ and suffixes $v$
with $|v|=k-x=y$. A matching key forces the first rank by its flag
and the second by its exact suffix. There are at most $2^{m-B}$
choices of $T'\subseteq D\setminus J$ for each $J$. Consequently
the right table has at most $R_0\binom dy$ records. Group this table
by key. Loop over the left prefix entries, and inside that loop over
the prepared suffix cuts. For each request, send the records for its
matching bucket to the signed sums and release that batch. A single
batch fits even if every right record has the same key. We pay for
every use of a bucket. Release the right table before changing address.

To enumerate the cells, filter prefix rows by both ranks before
crossing with suffixes of rank $k$. These cells and the scans of the
input tables fit $\cost(\mathcal S)$ since $R_1\binom dk\le S_0$
and $2^{m+d}\le\mathcal S$. Sum these storage bounds over the searches
as well as adding the work. As in Proposition~\ref{prop:cost}, there
are two factors of $P$ up to polynomials. The prime pool itself fits
by Lemma~\ref{lem:primes}, and the number of stages and batches
adds only polynomial overhead.
\end{proof}

\paragraph{Formal accounting for streams.}
The formal \lean{Schedule} extends the machine of
Section~\ref{sec:machine} with an operation \lean{gather}. A producer
can send a batch computed by an ordinary program, run a preparation
program and then another producer, or run a fixed producer on each
member of a list with common auxiliary data. The evaluator \lean{push}
uses a right fold so that grouping preserves list order. The relation
\lean{Traffic} counts producer work and temporary storage. It includes
the ordinary work, allocation and traversal of every batch. It adds
the preparation charges to both meters. Iteration adds work but takes
the maximum temporary storage of its children, with a stack charge
per list link.

More precisely, an allowance $a$ at parameter $u$ in \lean{Allowance}
pays for $(u+1)a$ work and $32a$ peak allocation. In addition to
\lean{gather} there is a \lean{serial} instruction for list maps, described below.
Elsewhere we use the ordinary meters and add allowances and control
costs, including across loop iterations. For \lean{gather}
write $l$ for the length of the entire logical stream. Let $w$
bound each record width plus $\bit(l)+1$. Take $r_0=l$ for grouping.
For signed sums it suffices that a list of at most $r_0$ keys covers
all records. This list is used only in the proof. In addition to
\lean{Traffic}, the rule charges
\[
  (l+1)(w+1)^2+1\quad\text{for work},\qquad
  (r_0+1)(w+1)^2+1\quad\text{in units of 32 for space}.
\]
For \emph{every sublist} of the stream the rule also requires a proof
that the resulting dictionary fits $16(r_0+1)(w+1)^2$ allocation units.
Theorem \lean{Flow.retained} proves this from the number of live trie
nodes, the widths of retained records and the carry bound on partial
sums. Cancellation never invalidates that bound.

In the bit implementation keep a private trie during accumulation.
Copy each retained item out of its batch, and reclaim replaced paths
and labels. The old and new paths can coexist during an update.
Only the affected path and label need work per insertion, including
one new list cell for grouping. This implements the immutable result
with the displayed space bound up to polynomial factors. The width
bounds are for analysis and do not have to be known before the stream
begins. All temporary objects of a completed producer call can be
released. The proof of Lemma~\ref{lem:streamsplit}
uses \lean{Provided.flowReadout}. The parameter $u$ determines how
the schedule is charged and has no effect on its execution.

\subsection{Peak storage at the faster time bound}\label{sec:peak}

We return to the profiles of Section~\ref{sec:rates}. Each split
contributes a table of $2^n$ short integers. Copy it out and release
all temporary storage before starting the next split. This allows
a different estimate for the tables and for the workspace used
to produce them. Put
\[
   \gamma_0=257998894/10^8,\qquad \gamma=257998897/10^8,\qquad
   H_n=\floor{\gamma^n}.
\]
In particular $2^n\le H_n$. We need the following estimates.
\begin{lemma}\label{lem:peakterms}
For every profile of the main algorithm,
\begin{align*}
 \max\{3^m,\,2^{n+k},\,S_0,\,3^d\}&\le4096\,\gamma_0^n,\\
                 Q2^n&\le4096\,C_n\,2.1^n.
\end{align*}
\end{lemma}
\begin{proof}
Use the argument of Lemma~\ref{lem:cap} with $p_j=1$, replacing $\rho$
in \eqref{eq:end} by the indicated base. For the first line, the
following five vectors and cap triples cover all but the last term
of $S_0$.
\[
\begin{array}{lll}
\toprule
\text{Quantity} & v & (g_1,g_2,g_3)\\
\midrule
3^m & (3\mid1)&(2.4,2.4,2.4)\\
3^d & (1\mid3)&(1.8,1.8,1.8)\\
2^{n+k} & (2,2,2\mid4,4,2)&(2.57,2.57,2.57)\\
R_0 2^k & (4,2,4\mid2,2,1)&(3.18,2.01,2.11)\\
R_0\binom dy &
 (40/11,20/9,40/11\mid50/31,50/19,50/31)&(2.78,2.33,2.50)\\
\bottomrule
\end{array}
\]
Use binomial terms at $.5$ and $.45$ for the two row bounds
respectively, and $.38$ for $\binom dy$.
For $R_1\binom dk$ form the primed fractions of Section~\ref{sec:rates}
at $t_S$. Set $\alpha=\langle A'/m'\rangle$,
$\beta'=\langle B'/m'\rangle$ and $\chi=\langle k'/d'\rangle$.
By a multinomial term on the prefix and a binomial term on the suffix,
we can take
\[
 v=\left(\frac1\alpha,\frac1{\beta'},\frac1{1-\alpha-\beta'}
              \ \bigg|\ \frac1\chi,\frac1\chi,\frac1{1-\chi}\right).
\]
Use the least caps in millionths satisfying \eqref{eq:axis}.
For the second line of the lemma use $\mathcal Q(.35)(2\mid2)$
with caps $2.09$ in all colors and $2.1$ as the base.
Substitution in \eqref{eq:axis} and \eqref{eq:end} gives strict
inequalities throughout. These seven vectors account for
$7\cdot110\cdot3$ axis and $7\cdot110\cdot2$ endpoint checks in
\lean{MSSC.Peak}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Use Lemma~\ref{lem:streamsplit} with
$u=\floor{P^2\mathcal B/H_n}$. Then
\[
 P^2\floor{\mathcal B/(u+1)}\le H_n,\qquad
 P^2\gamma_0^n\le\gamma^n .
\]
The first inequality uses $P^2\mathcal B < (u+1)H_n$. The second
uses $P^2\rho^n\le\sigma^n$ from Section~\ref{sec:rates} and
$\sigma\gamma_0<\rho\gamma$. Thus
$P^2\mathcal S\le20481(H_n+1)$, counting the last unit of
\eqref{eq:room} even when $n=0$. The costs per split are
$\cost(H_n)$ space and
$\cost((u+1)H_n)=\cost(P^2\mathcal B+H_n)$ work.

The sum of all output lengths for one profile, with repetitions,
is $\cost(Q2^n)=\cost(2.1^n)$ by Lemma~\ref{lem:peakterms}.
This pays for flattening and grouping the outputs as well.
The total work for the profile is at most
\[
    \cost\bigl(QP^2\mathcal B+QH_n\bigr)
        =\cost(\sigma^n),
\]
by the time estimate and $(21/20)\gamma<\sigma$. The same bound
holds over all profiles, both orders and all refinement steps. Their
number is polynomial. All input, output and cover generation costs
fit the space bound because the covers themselves can be built in
$\cost(2^n)$ time. The program uses the same certified counts as
before, proving the claim.
\end{proof}

The formal \lean{serial} instruction implements the release of each split's workspace.
For $j$ children, each with allowance $a$ at parameter $u$, let $w$
be an upper bound on the width of a returned table, including list
structure. The rule charges at least
\[
        j\bigl((u+1)a+w+1\bigr)+1\quad\text{work},\qquad
        a+j(w+1)+1\quad\text{space in units of 32}.
\]
These charges cover retaining every copied result and the active list
traversal. Its premise requires a derivation for each corresponding
input and output, including equal lengths of the two lists. The
evaluator still executes the same list map. At the top level take
$v=\floor{\floor{\sigma^n}/H_n}$. Then
\[
 \floor{\sigma^n}+1\le(v+1)H_n\le(v+1)(H_n+1)\le4\floor{\sigma^n}.
\]
Thus one allowance up to a polynomial times $H_n$ suffices for both
bounds at parameter $v$. Theorem \lean{MSSC.peak_correct} proves this
for the value schedule, including I/O and evaluator agreement.

\subsection{Independent passes}\label{sec:passes}

We now prove Theorem~\ref{thm:space}. The following numbers fix the
tradeoff between the number of passes and the work per pass.
\[
 \eta=2.706927,\quad \lambda=1.053514,\quad \tau=2.851786,
\]
\[
 R=\floor{(\eta/2)^n}+1,\quad v=\floor{\lambda^n},\quad T=(v+1)2^n.
\]
Run $R$ passes, each separately on the original inputs, with
$\cost(T)$ work and $\cost(2^n)$ peak allocation per pass. The
streaming lemma allows more work per pass, which lets us choose
larger active sets and reduce the number of passes. Keep a single
set of thresholds while processing a collection of cuts. A pass should
find the best cut in its collection whenever that cut is globally optimal.
For other outputs it may only have an upper bound.

Say a pass \emph{serves} a cut if, for every query \eqref{eq:eq}, the
pass reports a hit at the union whenever that cut satisfies the equation.
Require that every reported hit has a witness, and that each cut is served
by some fixed pass. These conditions suffice even when the queries depend
on past answers and differ across passes.

\begin{lemma}\label{lem:interval}
Run the refinement of Lemma~\ref{lem:refine} independently in each pass,
using only its own hits. The pointwise minimum of the resulting arrays
is \eqref{eq:problem}.
\end{lemma}
\begin{proof}
Fix one pass and output. With $i$ bits read, its provisional $H$ is at
least some feasible sum of prefixes and at most every such sum for a
served cut. This holds initially. On reading another bit, each served
sum is now at least $2H$. If it equals $2H$ or $2H+1$ it must produce
a hit for that threshold. Thus the next provisional value is still
at most each served sum. If the pass has a hit, the new value is attained.
In the default case the old feasible cut gives a new sum at most $2H+2$,
as required. This proves both inequalities by induction.

The rule also gives $0\le H\le2(2^i-1)$. After the final subtraction
of $2^{\beta+1}$ the result has magnitude below $2^{\beta+1}$ by this
upper bound and the feasible lower bound. Even a pass serving no cuts
at that output cannot undershoot the true answer. A pass serving an
optimal cut gives equality.
\end{proof}

Use the following convention for dividing any generated list of length
$l$ over the passes. With $s=\floor{l/R}+1$, give index $t$ starting at
zero to pass $\floor{t/s}$. This index of a pass is below $R$ and each
pass gets at most $s$ entries. We charge generating and filtering the
whole list on every pass, including those with an empty share.

\subsection{Two ways to serve a profile}

Process all triples $(i,j,k)$ with $i+j+k=n$ and $i\le j$, in both
orientations of $X,Y$. For any triple of total $l$, write
\[
 W(i,j,k)=\frac{l!}{i!\,j!\,k!},\qquad
 \Pi(i,j,k)=\frac{l^l}{i^i j^j k^k},\qquad 0^0=1 .
\]
Abbreviate the first number by $W$. A hit adds one at the output,
so repetitions are harmless. The following tests are independent.
We use every method whose conditions hold.

\paragraph{Direct testing when $W\le T R$.}
For each possible allocation of the totals between the first
$\floor{n/2}$ positions and the rest, generate both lists $A,B$ of
colorings by filtering all colorings on the respective halves. There
are at most $3^{\ceil{n/2}}\le 2^{n+1}$ on either half. Divide $A$
among the passes. Test each coloring in the pass's share against every
coloring in $B$ by evaluating \eqref{eq:eq} on the concatenated cut.
The number of pairs per pass for this allocation is at most
\[
          |A|\,|B|/R+|B|\le W/R+|B|\le 3T .
\]
For each member of the share, send one batch of $|B|$ votes, one
for a match and zero otherwise, to a dictionary of signed sums.
There are at most $2^n$ keys. Scan the cube for the positive sums.
All allocations of the totals together cost $\cost(T)$ time and
$\cost(2^n)$ peak space per pass, and every cut of this profile is
tested on some pass.

\paragraph{Fixing some coordinates.}
Table~\ref{tab:batch} gives ten patterns. In each row put
\[
 r=\floor{n/N},\quad m=2a+b,\quad k'=2x,\quad d=k'+z,\quad w=m+d .
\]
The active prefix has color totals $r(a,b,a)$, the active suffix
$r(x,x,z)$. The remaining $n-wr$ positions are frozen, with all colors
specified by the task. For this row require
\begin{equation}\label{eq:win}
        r(a+x,b+x,a+z)\le(i,j,k),\qquad W\,10^{6n}\le G^n ,
\end{equation}
where the first comparison is componentwise.

\begin{table}[!htbp]
\centering
\caption{Patterns for independent passes. Each row uses
$U=V=u/10^6$, $p=1/2$ and $q=q_0/10^6$ in \eqref{eq:tilts}.
The multiplier is $c=\floor{\lambda^N}$.}\label{tab:batch}
\small
\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
Row & $N$ & $a$ & $b$ & $x$ & $z$ & $u$ & $q_0$ & $G$\\
\midrule
1 & 2198 & 261 & 569 & 163 & 265 & 521178 & 260770 & 3000000\\
2 & 3344 & 398 & 863 & 248 & 402 & 522877 & 260096 & 2999999\\
3 & 3425 & 408 & 882 & 254 & 412 & 523834 & 259717 & 2999972\\
4 & 3183 & 381 & 813 & 236 & 382 & 527936 & 258095 & 2999929\\
5 & 2673 & 326 & 660 & 198 & 319 & 544673 & 251524 & 2999626\\
6 & 310 & 38 & 72 & 23 & 40 & 566045 & 243243 & 2997147\\
7 & 82 & 10 & 16 & 6 & 14 & 621773 & 222222 & 2981772\\
8 & 55 & 7 & 11 & 3 & 11 & 627794 & 220000 & 2898645\\
9 & 153 & 18 & 45 & 12 & 11 & 478907 & 277778 & 2944978\\
10 & 55 & 7 & 14 & 3 & 6 & 548584 & 250000 & 2865700\\
\bottomrule
\end{tabular}
\end{table}

Use Lemma~\ref{lem:cover} to select sets of $wr$ active positions with the
specified totals. Apply it again on $wr$ positions to select $dr$ suffix
positions with the specified suffix totals. Form the Cartesian product of
these two lists and the list of all colorings of the frozen positions
with the residual totals. A member of this product is one task.
Coordinates within each selected part keep their original order.
Divide the list of tasks over the passes.

In a task with frozen left and right parts $U_0,V_0$, restrict the
tables $X,Y,Z$ to frozen parts $U_0,V_0,U_0\cup V_0$, respectively.
For each table, scan the full cube, filter by the specified frozen
bits, then store by the remaining bits in prefix and suffix order.
This key is a bijection on the filtered domain. Run the algorithm
of Lemma~\ref{lem:streamsplit} on this one split of the active positions.
Scan all outputs with the correct frozen union, reporting a hit for
each whose active key has positive count. Together these conversions
take $\cost(2^n)$ time. A counted cut extends to a valid witness by
restoring the frozen bits. Conversely, each original cut has a task
by the two cover guarantees and enumeration of the frozen coloring.
The assignment to a pass depends only on positions and ranks. Thus
that pass serves the cut for all thresholds.

\subsection{Checking the ten patterns}

For a row set
\[
     A_*=\Pi(a,b,a),\qquad B_*=\Pi(x,x,z),\qquad
     D=1023\cdot2^{N-10}.
\]
Write $\Lambda_L,\Lambda_M$ for the two values of $\Lambda$ from
Section~\ref{sec:weights} with unscaled prefix ranks $a,b,a$.
The saving in the dense work and the work multiplier in a pass
can now be chosen separately because we store only requested ranks.
For $0<j<d$ define $E_j=d^d/(j^j(d-j)^{d-j})$. Write $A_*=a_0/a_1$
as a ratio of positive integers and take
\[
         c=\floor{\lambda^N},\qquad
         c'=\floor{\frac{Dc\,a_1-1}{2^d a_0}} .
\]
Thus $c'$ is the largest integer with $A_*2^d c'<Dc$.
The following are strict rational checks for \emph{each} row of
Table~\ref{tab:batch}, obtained by substitution and clearing positive
denominators.
\begin{align}
 \max\{3^m2^{k'},\ 2^{m+d+k'},\ 3^d\}&<D,\label{eq:batch-prices}\\
 A_*\max\{2^{k'},E_{k'}, E_x\}&< D,\notag\\
 \max\{3^m2^d,\ 2^{m+d+2k'},\ A_*2^d c'\}&<Dc,\notag\\
 \max\{(5/2)^m2^{d+k'},\ \Lambda_L B_* 2^{k'},\ \Lambda_M B_*\}&<Dcc',\notag\\
             (2G/2706927)^N&< A_* B_* .\label{eq:volume}
\end{align}
The Lean checks are in \lean{Reserve.Pattern}. Each row also has
$c,c'\ge1$, $10\le N\le2000$, $N/2\le w\le N$ and $k'\le512$.

\begin{lemma}\label{lem:onejob}
A task costs $\cost(T)$ time and $\cost(2^n)$ peak space,
including the two searches.
\end{lemma}
\begin{proof}
For a split with lengths $mr,dr$ use
\[
        s_0=\floor{\log_2((c')^r)},\qquad
        \mathcal B=2(Dc)^r,\qquad u=c^r .
\]
The prefix row count $R_0=\binom{mr}{br}2^{(m-b)r}$ is at most
$A_*^r$ by bounding the term of degree $br$ in the binomial
expansion of $(b+2a)^{mr}$ by its sum. Similarly $H\le B_*^r$
by the multinomial expansion, and $K\le 2^{k'r}$. The two tilted
bounds at these dimensions are $\Lambda_L^r,\Lambda_M^r$.
In \eqref{eq:fees}, $F_2,F_3\le 2^{(m+d+2k')r}$. Raising
the work inequalities above to the $r$th power and using
$2^{s_0}\le(c')^r<2^{s_0+1}$ gives \eqref{eq:budget},
also when $r=0$. In particular $D_0 2^{s_0}\le (Dc)^r$ and
$F_4,F_5,F_6$ are at most $(Dcc')^r<\mathcal B\,2^{s_0}$.

To bound \eqref{eq:room}, use $R_1\le R_0$ and
$\binom{dr}{jr}\le E_j^r$ for $j=k',x$. Thus $S_0\le D^r$.
The terms $3^{mr}$, $2^{(m+d+k')r}$ and $3^{dr}$ also fit $D^r$
individually. Since $\mathcal B/(u+1)\le 2D^r$, we have
$\mathcal S\le8D^r$.

For the search exponent $h$ in \eqref{eq:seeds},
$67108864h\le k'r\le512r$. The integer check
$4\cdot1023^{2048}<1024^{2048}$ gives
\[
              P^2\mathcal S\le8\cdot4^hD^r\le8\cdot 2^{Nr}\le 8\cdot2^n .
\]
Since $u=c^r\le\lambda^{Nr}\le\lambda^n$ we have $u\le v$.
Lemma~\ref{lem:streamsplit} and the conversion bound prove the claim.
\end{proof}

\begin{lemma}\label{lem:tasklist}
For a row satisfying \eqref{eq:win}, the task list can be generated
in $\cost(2^n)$ time and has length $\cost(R)$.
\end{lemma}
\begin{proof}
A task represents
$V=W(ar,br,ar)W(xr,xr,zr)$ colorings.
Let $Q_1,Q_2$ be the two ratios of Lemma~\ref{lem:cover} and
$W_0$ the number of possible frozen colorings. Then
$Q_1 Q_2 W_0 V=W$. Indeed, in each use of the lemma, counting
pairs of a coloring and a compatible selection gives the same total
whether one chooses the coloring or the selected positions first.
This gives the displayed identity by cancellation. Hence the number
of tasks is at most $L_2(n)^2 W/V$.

For any triple of total $l$ its multinomial coefficient is at least
its $\Pi$ divided by $(l+1)^2$. First extract one color, then a
second by two binomial coefficients. For $\binom{d'}{t}$, the term
with $t$ selections in $(t+(d'-t))^{d'}$ is a maximum by ratios of
successive terms, so at least $1/(d'+1)$ of the sum. This includes
the endpoint cases. Multiplying the two bounds gives the claim.
In particular $V\ge(A_* B_*)^r/(n+1)^4$. Now
\[
 W\le (G/10^6)^n
     \le 3^{3500}(\eta/2)^{Nr}(A_* B_*)^r
     \le 3^{3500}R(n+1)^4 V ,
\]
by \eqref{eq:volume} and $0\le n-Nr<3500$. This proves the length
bound, so each pass receives polynomially many tasks.

Each cover costs $\cost(2^n)$. Generating the frozen list by filtering
all colorings costs $\cost(3^{n-wr})$, within $\cost(2^n)$ since
$2(n-wr)\le n+3500$. Forming the product costs time proportional to
its length up to polynomial factors, since each list is nonempty.
Finally $R\le2^n+1$. This pays for constructing and indexing the
entire product on each pass.
\end{proof}

\paragraph{Coverage.}
We give the remaining checks that every profile is handled. For a
color of size $t$, $W\le\binom nt2^{n-t}$. The following triples
$(A,D',B)$ satisfy
\begin{equation}\label{eq:tail}
     (2D'\cdot10^6)^{D'}<
        (2AB)^A\big((D'-A)B\big)^{D'-A}.
\end{equation}
\[
\begin{gathered}
 (19,100,2851700),\quad (61,125,2851700),\quad(197,1000,2865700),\\
(49,200,2944978),\quad (1669,5000,2999999),\quad (1677,5000,2999972),\\
(1683,5000,2999929),\quad(213,625,2999626),\quad(177,500,2997147),\\
(193,500,2981772),\quad (23,50,2898645).
\end{gathered}
\]
These are direct integer powers. If $A/D'<1/3$ use $D't\le An$,
and if $A/D'>1/3$ use $D't\ge An$. In either case
$W\le(B/10^6)^n$. Indeed
\[
 W(2A)^t(D'-A)^{n-t}\le(2D')^n
\]
by a single binomial term. The factor multiplying $W$ is at least
its value at $t=An/D'$ by monotonicity, so the claim follows on
raising to $D'$ and using \eqref{eq:tail}.

If $\min(i,k)\le .190n$ or $\max(j,k)\ge .488n$, the first
two checks give
\[
       W\le 2.8517^n\le(\eta\lambda)^n\le RT
       \qquad (2.8517<\eta\lambda=2.851785491478<\tau).
\]
This allows direct testing. For the remaining profiles take the
first applicable case below.
\begin{itemize}
\item For $i\le .197n$ we have $j,k\ge .315n$. Use row 10.
\item For $k\le .245n$ we have $j\ge .377n$ since $i\le j$. Use row 9.
\item For $j\ge .3331n$ use row 1 and $W\le 3^n$.
\item For rows 2 through 8 take the first with $j/n$ at least the
indicated lower bound. The corresponding lower bound on $k/n$ follows
from $i\le j$ and failure of the preceding case.
\[
\begin{array}{lrrrrrrr}
\toprule
\text{Row}&2&3&4&5&6&7&8\\
\midrule
j/n & .3323 & .3317 & .3296 & .3210 & .3070 & .2700 & .2560\\
k/n & .3338 & .3354 & .3366 & .3408 & .3540 & .3860 & .4600\\
\bottomrule
\end{array}
\]
Here $j\ge .256n$ since $k<.488n$ and $i\le j$. In row 6 we have
used $.3540$ in place of the stronger $.3580$.
\end{itemize}
In each case these bounds dominate the active totals in the table,
using $r\le n/N$. The last nine triples in \eqref{eq:tail} give the
required growth tests in order for rows 10, 9 and 2 through 8, applied
to $t=i$ for row 10 and $t=k$ for the others. This proves \eqref{eq:win}
for the specified choice in every case.

\begin{proof}[Proof of Theorem~\ref{thm:space}]
Each pass handles polynomially many profiles, tasks per pattern,
orientations and bit stages. The direct bound and
Lemmas~\ref{lem:onejob} and~\ref{lem:tasklist} put the total work per
pass within $\cost(T)$ and peak space within $\cost(2^n)$. This
includes the scans of the arrays, building the two threshold tables
at each stage, accumulating votes by key and writing the results.
The lists, votes and powers use integers of polynomial bit length.
For $n\le16$ the formal program simply computes the direct solution
on every pass.

Start with an array of $2^{\beta+1}-1$ and run the passes from
$R-1$ down to zero. After each pass merge by pointwise minimum,
copying the flat result out and releasing the entire workspace.
The initial value is an upper bound, so the coverage argument and
Lemma~\ref{lem:interval} prove correctness. The loop has constant
control depth apart from the current pass. Computing $R$ itself
takes polynomial time by successive multiplication and long division
on $O(n+1)$ bits. The loop setup, counters, copies and merging use
$\cost(2^n)$ per pass including at the boundary. Since
\[
       (R+1)T\le 6(\eta\lambda)^n\le 6(\floor{\tau^n}+1),
\]
the total time is $\cost(\tau^n)$ and the peak space is $\cost(2^n)$.
\end{proof}

The formal theorem \lean{MSSC.batched_convolution} uses the relation
\lean{Passes} and evaluator \lean{repeatPass}. A fixed schedule
receives the ordinary instance and a pass index. For allowance $a$
at parameter $v$, each iteration adds $(v+1)a$ work and a local
charge of $128\cdot2^n(n+\beta+2)^3$. The space meter takes a
maximum over iterations of $32a$ plus the same local charge. The
terminal case pays the local charge once more. The proof bounds work
and space by $(n+\beta+2)^e$ times $\floor{\tau^n}+1$ and $2^n$,
respectively, and proves evaluator agreement at sufficient fuel.

\section{Numerical tie breaking}\label{sec:indices}

\begin{proof}[Proof of Corollary~\ref{thm:arg}]
Identify each subset with its integer mask and set $B=2^n$. Form
\[
              f'(T)=Bf(T)+T,\qquad g'(U)=Bg(U).
\]
Both new inputs have magnitude below $2^{n+\beta}$, since
$B(2^\beta-1)+(B-1)=2^{n+\beta}-1$. Each candidate becomes
$B(f(T)+g(S\setminus T))+T$. Every lower sum strictly precedes every
higher sum, and for equal sums the candidates are ordered by $T$.
Divide each result by $B$ with Euclidean remainder. The quotient is
$h(S)$ and the remainder is the smallest attaining index, even for
negative values. For instance, at $B=8$ a minimum $-3$ attained at
indices $2$ and $5$ would give $-22$ and $-19$, so the first wins,
with quotient $-3$ and remainder $2$. At $n=0$ the divisor is one
and the remainder is zero.

Use either algorithm with bit bound $n+\beta$ and pay $\cost(2^n)$
work and space for packing and unpacking. The change of bit bound
preserves the polynomial factors in both algorithms.
\end{proof}

The Lean theorem \lean{MSSC.convolution_with_witnesses} proves
the faster time bound with cumulative allocation. The program
\lean{Header.both} finds both sizes, then \lean{witnessAlgorithm} generates the index sequence, zips it with the
first input, scales both inputs, calls \lean{algorithm} once, and writes
two lists using division and remainder. The bound includes a separate
I/O allowance of $2\cdot2^n(n+\beta+2)^3$ for this version.

The theorem \lean{MSSC.streamed_convolution} uses \lean{Header.serial}.
It finds the sizes and uses the same packing around the serial schedule,
giving both bounds of
Theorem~\ref{thm:main}. The theorem \lean{MSSC.batched_with_witnesses}
does this for Theorem~\ref{thm:space}. It uses \lean{Pipeline}
to charge the two conversions their full work and cumulative
allocations, plus the work and peak space of \lean{Passes}. Its
local overhead is $128\cdot2^n(2n+\beta+2)^3$, covering the larger
intermediate arrays, decoding and control. Both theorems include
the corresponding evaluator guarantee.

\section{Quadratic dependence on the bit bound}\label{sec:width}

The polynomial in the first construction can have very high degree in
$\beta$. Two effects are important. The refinement takes $\beta+1$
steps, and each of the inner prime searches has a cost depending on the
input precision. We keep refinement and reduce the precision of its
queries by a separate search. Write $k=\beta+1$, $H_n=\floor{\gamma^n}$
and $v=\floor{\floor{\sigma^n}/H_n}$, as in Section~\ref{sec:peak}.
Throughout this section $O_n$ suppresses only a fixed polynomial in
$n+2$. In particular it hides no dependence on $k$.

\begin{proposition}\label{prop:width}
One schedule for the values and least witnesses has allowance
$O_n(k^2 H_n)$ at parameter $v$.
\end{proposition}
\begin{proof}
We first compute values only. The proof splits into two cases at
$\beta=2^{\floor{n/6}}$, sending all instances with $n\le16$ to
the second case. Reading the input and building its tries cost
$O_n(2^n k)$ with the linear charge for accumulation.
The comparison for choosing the branch uses the binary header
and a power of two of $O(n+1)$ bits.

\paragraph{Shortening the equality queries.}
Suppose $n>16$ and $\beta<2^{\floor{n/6}}$. We have
\begin{equation}\label{eq:shelf}
     2^n k^2\le H_n
\end{equation}
by $2^8\le\gamma^6$ and $2\le\gamma$. The binary length of $k$ is
$O(n+1)$, though its value can be exponential in $n$.

Fix one of the queries from Lemma~\ref{lem:refine}, and put
$r=\beta+4$. Let $\mathcal D_S$ be the list of all differences
$X(U)+Y(V)-Z(S)$ in cells contributing at $S$. Include both
orientations, every rank pair in the enumeration and every copy of
every split. These lists are for the analysis only. Their multisets
of indices depend only on $n,S$ and the fixed covering procedure.
The exact score returned by the method of Sections~\ref{sec:cover}--%
\ref{sec:peak} counts the zeros in each list.

For $L\ge1$ let $c_L(S)$ count entries of $\mathcal D_S$ divisible
by $L$. Obtain this table from two calls of the same exact counting
procedure. Use $X\bmod L$, $Y\bmod L$ and, in turn, $Z\bmod L$
and $(Z\bmod L)+L$. Add the two answer tables. Indeed, the sum of
the first two residues is between $0$ and $2L-2$, so exactly one
of these equalities holds for each divisible entry. The residues
are Euclidean, including for negative operands. Multiplicities agree
because the calls use the same indexed cuts. In particular
$C(1)=\sum_S c_1(S)$ counts all entries. Its bit length is
$O(n+1)$ by the polynomial number of profiles, the
$\operatorname{poly}(n+2)2^n$ bound on the number of splits per
profile and the $3^n$ bound on cuts per split.

Start at $L=1$. In each round choose the prime $p$ minimizing
$C(pL)=\sum_S c_{pL}(S)$ among all primes below $2^w$, where
\[
   z=\bit(r+2),\qquad w=z+2\bit(z)+10.
\]
Set $L\gets pL$. The candidate list is the same in every round.
To see that it has at least $2(r+2)$ members, note that $w\le10z$
and
\[
 4w^2(r+2) \le 400z^2(r+2) < 2^w
                       \le 65536 z^2(r+2).
\]
Here $a\le2^{\bit(a)}\le4a$ for $a\ge1$. Apply the proof of
Lemma~\ref{lem:primes} with $j=2w^2(r+2)$.

Write $C(L)=C_0+E(L)$, separating out the exact zeros.
For each nonzero divisible entry $D$, an extension keeps it only
if $p$ divides $D/L$. As $|D|\le 3\cdot2^r\le2^{r+2}$,
there are at most $r+2$ such primes. Averaging with multiplicities
shows that the chosen extension at least halves $E$. It does so
without knowing $C_0$, which is the same for every candidate.
This argument works even if a prime repeats. After $\bit(C(1))+1$
rounds the remaining error is an integer less than one, hence zero.
The final $c_L(S)$ is the exact count at every $S$.

All moduli have $O((n+1)\log(k+2))$ bits. Each of the two reduced
calls at a trial has precision $\bit(L)+1$, polynomial in $n$.
By Section~\ref{sec:peak} they use allowance $O_n(H_n)$.
Reducing all long entries and writing the new tries cost
$O_n(2^n k)$ per trial, covered by \eqref{eq:shelf}. The pool
of $O_n(k)$ candidates can be reconstructed by trial division
in $O_n(k^2)$ work. Accumulating totals and selecting the minimum
charge all candidates. Thus the allowance for a query, even summing
the allowances of all the trials, is $O_n(kH_n)$.

Forming the next prefixes, thresholds and state and removing the
final shift use at most $O_n(2^n k^2)$ per step. In particular a
power of two with $O(k)$ bits can be made by $O(k)$ doublings of
linear cost each. The product of operand lengths for division
or multiplication here is $O_n(k^2)$. The $k$ steps of Lemma~\ref{lem:refine},
including both queries per step, fit $O_n(k^2 H_n)$.

\paragraph{Grouping outputs for long entries.}
Otherwise set $d=\floor{n/10}$. Partition the outputs by their first
$d$ bits $A$. For each suffix $V$ enumerate the cuts of $A\cup V$,
forming a list of signed sums and scanning it for the minimum. These operations have
linear bit cost. All key operations are on masks of length $O(n+1)$.
A whole group thus has work and cumulative allocation at most
\[
   O_n\left(k\,2^{|A|}\sum_{V\subseteq[n-d]}2^{|V|}\right)
      =O_n\bigl(k\,2^{|A|}3^{n-d}\bigr).
\]
The two inequalities needed for a common workspace are
\begin{equation}\label{eq:groups}
    2^d\le v,\qquad 2^d3^{n-d}\le 3^{30} k H_n.
\end{equation}
For the first, $2\gamma^{10}\le\sigma^{10}$ gives
$2^dH_n\le\floor{\sigma^n}$. For the second, $n\le16$ is
immediate. Otherwise $2^{\floor{n/6}}\le\beta$. Write
$j=\floor{n/30}$. From $d\le3j+3$, $n-d\le27j+27$ and
$2^3 3^{27}\le2^5\gamma^{30}$ we obtain
\[
 2^d3^{n-d}\le 3^{30}(2^3 3^{27})^j
    \le 3^{30}2^{\floor{n/6}}\gamma^n.
\]
Since $2^{\floor{n/6}}\le H_n$, replacing $\gamma^n$ by
$H_n+1$ gives \eqref{eq:groups}. These comparisons are integer
power tests after clearing denominators.

Run the groups in order using the serial rule of Section~\ref{sec:peak}
with local parameter zero and allowance $O_n(k^2 H_n)$ per group.
The first inequality in \eqref{eq:groups} pays for their work
at parameter $v$. A returned list has width at most
$2^{n-d}(\beta+4)+1$, so retaining and concatenating all the lists
costs $O_n(2^n k)$ in both meters. This gives the required peak.
The group order followed by suffix order is the original output order.

\paragraph{Witnesses and final charges.}
The two scans of Section~\ref{sec:indices} cost $O_n(2^n k)$
with the full multiplication, division and remainder charges.
The packed call has bit bound $n+\beta$ and
$n+\beta+1\le(n+2)k$. Thus the joint allowance still holds.
Theorem \lean{MSSC.quadratic_bit_convolution} gives a single exponent
$e$ and an allowance $a$ for each input such that, with
$I=2\cdot 2^n(n+\beta+2)^2$,
\[
 \begin{aligned}
 (v+1)a+I&\le(n+2)^e k^2(\floor{\sigma^n}+1),\\
     32a+I&\le(n+2)^e k^2(H_n+1).
 \end{aligned}
\]
It includes both outputs, uniqueness and evaluation at any sufficient
fuel. Section~\ref{sec:machine} explains the extra overhead in the
physical bit implementation.
\end{proof}

\section{Reusing short equality tests across bits}\label{sec:blocks}

We now avoid paying for a full-width search at every bit.
A search at a block boundary will certify all the individual cuts
needed later in that block. We can afford to scan the long input at
every step, provided the repeated prime trials use only the shorter
operands. Write $k,H_n,v$ and $O_n$ as in Section~\ref{sec:width}.

\begin{proof}[Proof of Theorem~\ref{thm:width}]
Set
\[
 r=2^{\floor{\bit(k)/3}+1},\qquad k\le r^3\le 32 k.
\]
The inequalities follow from $k\le 2^{\bit(k)}\le4k$.
Our target allowance at parameter $v$ is $O_n(krH_n)$.
First suppose $n>16$ and $\beta<2^{\floor{n/3}}$. In this case
\begin{equation}\label{eq:linear-shelf}
 k^2\le 2^n k\le H_n ,
\end{equation}
since $2^4\le\gamma^3$ and $2\le\gamma$.

\paragraph{Individual certificates.}
Consider tables with absolute values at most $2^a$,
where $a=O_n(l)$ for a positive integer $l=O_n(k)$.
The search in Section~\ref{sec:width} costs $O_n(lH_n)$
in allowance. Indeed, $\bit(a)=O_n(1)$, and the candidate pool
and the number of trials are $O_n(l)$. Generating the pool by
trial division costs $O_n(l^2)$, covered by \eqref{eq:linear-shelf}.
The candidate moduli have $O_n(1)$ bits. Reduction and construction
of the three tries for each trial cost $O_n(2^n l)$ by the
product-of-lengths charge for remainders and the linear charge for
signed accumulation. This fits $O_n(H_n)$ per trial, along with the
two reduced calls and all output processing.

The selected modulus $M$ has a pointwise guarantee. For \emph{each}
$U\dis V=S$, divisibility of $X(U)+Y(V)-Z(S)$ by $M$ implies equality
to zero. Indeed, the rank cover places this particular cut in some
cell in at least one orientation, and the search removes every
nonzero divisible difference. The absence of false hits will allow us
to take a product of moduli without needing relatively prime factors.

\paragraph{What we save.}
Write $X_i,Y_i$ for the first $i$ bits of the shifted inputs and
$H_i$ for the table of their minima. Suppress the arguments $U,V,S$
in statements about a fixed cut. Put
\[
 z_i=X_i+Y_i-H_i,\qquad D=\{-1,0,1\}.
\]
At a boundary $i$ store three offset tables $A,B,C$ and a short list
$T$ of integers called tags. Require the equivalences
\begin{equation}\label{eq:guard}
 z_i=c\quad\Longleftrightarrow\quad
 \exists\, t\in T,\quad z_i=A+B-C+t+c
 \qquad(c\in D)
\end{equation}
for every cut. We also keep an integer $w=O_n(1)$ bounding
$|X_i-A|,|Y_i-B|,|H_i-C|$ and every $|t|$ by $2^w$.
At $i=0$ all tables vanish, $T=[0]$ and $w=0$.

At position $j\ge i$ use the same offsets and tags multiplied by
$2^{j-i}$. To prove \eqref{eq:guard} still holds, let $o$ range over
the current scaled values of $A+B-C+t$. For any integer $y$ with
$|y-2z_j|\le 2$ and $c\in D$, we have
\begin{equation}\label{eq:extend}
 y=c\quad\Longleftrightarrow\quad
       \exists\,o,\quad y=2o+c.
\end{equation}
On the left, $|2z_j|\le3$, so $z_j\in D$.
Using the old equivalence at $c'=z_j$ supplies $o=0$.
On the right, $|2(z_j-o)|\le3$, so $c'=z_j-o\in D$.
The old equivalence at $c'$ now forces $z_j=c'$, hence $o=0$.
Both $X_j$ and $Y_j$ gain a bit and $H_j$ gains an increment
in $\{0,1,2\}$ after doubling, by Lemma~\ref{lem:refine}.
Thus $y=z_{j+1}$ proves the induction. We can also take
$y=X_{j+1}+Y_{j+1}-2H_j$ for the next two tests.
The negative guard is useful even though $z_j$ is nonnegative.
For example, gap $2$ with an offset $3$ passes the equivalences for
$0,1$ alone. After a perturbation $+2$ the new gap $6$ equals the
doubled offset, a spurious zero test. Guard $-1$ excludes this example.

\paragraph{Loading and refreshing.}
At $j$ let $d=j-i$ and form
\[
 P=X_j-2^d A,\quad Q=Y_j-2^d B,\quad R=H_j-2^d C,
 \quad T'=2^d T.
\]
Each of the three residuals has absolute value plus two at most
$2^{w+2+d}$, by induction using the same increments.
The tags satisfy the same absolute bound. For each $t\in T'$ and
$c\in D$ use an individual certificate for
\[
                  P+Q=R+t+c .
\]
Three additional bits in the query suffice. Multiply all the
selected moduli to obtain $L$, of polynomial bit length whenever
the tag list has polynomial length. Replace the offsets by
\[
 A'=X_j-(P\bmod L),\quad B'=Y_j-(Q\bmod L),\quad
 C'=H_j-(R\bmod L).
\]
The new tags are $(t\bmod L)+eL$ for $t\in T'$ and $e\in D$,
and the new width is $\bit(L)+2$.

Indeed, a tested equality holds if and only if it holds modulo $L$,
by the corresponding factor of $L$. The integer
\[
 (P\bmod L)+(Q\bmod L)-(R\bmod L)-(t\bmod L)-c
\]
is strictly between $-2L$ and $2L$. It is divisible by $L$ exactly
when it equals $eL$ for some $e\in D$. Substituting the new offsets
and tags proves \eqref{eq:guard} at $j$. The width bound follows
from Euclidean division. Repeated tags cause no problem.

For a bit step at $j<k$, use $X_{j+1},Y_{j+1},2H_j$ instead
of $X_j,Y_j,H_j$ and scale the old offsets and tags by $2^{d+1}$.
The bound on residuals increases by one bit. For each $c=0,1$ add
the exact nonnegative answer tables over the tags. By
\eqref{eq:extend} the sum is positive exactly when some cut attains
$2H_j+c$. This gives $H_{j+1}$ as before. The actual loop state is
the whole table $H_j$, initially zero. Computing the needed prefixes
by shifts, looking up all the offsets, saving a boundary or updating
the state each costs $O_n(2^n k)$ apart from the searches. In
particular even the offsets of a saved boundary may have $O_n(k)$
bits. We pay this cost using \eqref{eq:linear-shelf}.

\paragraph{Three levels.}
Pad the interval to length $r^3$ by capping every position at $k$.
In each of $r$ successive blocks of length $r^2$, refresh once
from the initial boundary. Within each such block, refresh from
its start at the beginning of each subblock of length $r$.
Use the latter boundary for each of the $r$ bit steps.
A sibling always uses its parent, so the tag list has size at
most $3^2=9$, irrespective of the total number of refreshes.
Costs include the padded iterations, which leave $H_k$ unchanged.

The respective numbers of operations are $r,r^2,r^3$. Their
individual allowances are $O_n(r^3 H_n)$, $O_n(r^2 H_n)$ and $O_n(r H_n)$,
by the distance from the relevant boundary. These include all
tests, adding the answer tables, forming the products and scanning
the long arrays. The sum is $O_n(r^4 H_n)=O_n(krH_n)$.
All loop indices and the headers specifying widths and lengths
have polynomial bit length in $n$. The construction in
\lean{Chunks.levels} gives a finite schedule for each fixed depth.

\paragraph{Adaptive enumeration.}
In the other regime set $B=2^{\floor{n/10}}H_n$. Then
\[
 2^n\le B\le3^n,\qquad
 3^n\le 3^{10}(v+1)B,\qquad B\le4rH_n .
\]
For the upper bounds use $2\gamma^{10}\le3^{10}$ and
$3^{10}\le2\sigma^{10}$, writing $n=10j+s$, $0\le s<10$.
In particular $3^{10j}\le2^j\sigma^n$ and
$\sigma^n\le\floor{\sigma^n}+1\le(v+1)H_n$.
If $n>16$, $2^{\floor{n/3}}\le\beta$ implies
$2^{\floor{n/10}}\le r$ by the definition of $r$.
The constant four suffices also for $n\le16$.

Group outputs by variable-length prefixes $u$.
Write $\ell$ for the prefix length and $|u|$ for its number of ones.
The number of cuts in the group is
$W(u)=2^{|u|}3^{n-\ell}$. Starting with the empty prefix, replace
each prefix of weight greater than $B$ by its two children in
lexicographic order, retaining the others. The two weights are
$W(u)/3$ and $2W(u)/3$. After $n$ passes every weight is at most
$B$, since a complete mask has weight at most $2^n$.
All weights remain at least $B/3$, and the total stays $3^n$.
Thus every list has length at most $3^{11}(v+1)$.
For example, at $n=10$ we have $B=26134$ and the final list is
$0,10,110,111$, in that order.

The list is built explicitly by scans and comparisons of $O(n+1)$-bit
numbers. Each final group runs the direct algorithm on its suffixes
with local parameter zero and cost $O_n(k B)=O_n(krH_n)$.
The group count pays for the work at parameter $v$.
If the list length is $a$, then
\[
        a\,2^n H_n\le 3\cdot6^n\le12H_n^2,
\]
using $6\le\gamma^2$ and $\gamma^n\le 2H_n$.
This also pays for building all the lists and for copying
$O_n(2^n k)$ bits of output per group. Concatenation preserves the
original mask order.

\paragraph{Conversions.}
Reading, writing, packing and unpacking now cost $O_n(2^n k)$.
In particular the multiplier or divisor in Section~\ref{sec:indices}
has $O(n+1)$ bits. Under packing, $k$ increases to $k+n\le(n+2)k$
and $r$ increases by a factor at most $(n+2)^2$, by the cube bounds.
The theorem \lean{MSSC.blockwise_convolution} gives the two arrays
and an allowance $a$ satisfying, for one absolute exponent $e$ and
$I=2\cdot2^n(n+\beta+2)$,
\[
 (v+1)a+I\le(n+2)^e kr(\floor{\sigma^n}+1),
 \qquad
 32a+I\le(n+2)^e kr(H_n+1).
\]
This includes the choices of both regimes for the packed instance
and the full cost of extracting both arrays.
\end{proof}

\section{Refining long inputs by digits}\label{sec:digits}

The block method has two limitations. Its exponent in the bit bound
comes from the number of levels. Also, the direct branch needs to
pay for $3^n$ sums of full length. We increase the number of levels
in the short branch and replace the long branch. In the latter we
can afford to list every cut. We will keep a list of candidates
for each output, paying for expensive comparisons only in proportion
to the number of candidates we discard permanently.

\begin{proof}[Proof of Theorem~\ref{thm:digits}]
Pack the witness first and write $K=n+\beta+1$. Bias both packed
inputs by $2^{K-1}$, so each lies in $[0,2^K)$. Fix $J\ge1$ and
write $O_J'$ to suppress a polynomial in $n+\bit(K)+2$ depending
only on $J$. We bound the allowance at parameter $v$ from
Section~\ref{sec:width}. The goal is $O_J'(K r H_n)$, where
\[
 r=\begin{cases}
      2^{\floor{\bit(K)/J}+1},& K\le 2^{\floor{n/3}},\\
      1,& K>2^{\floor{n/3}}.
    \end{cases}
\]
For $n\le16$, direct enumeration on the signed packed inputs costs
$O_J'(K3^n)$, within the goal. Take $n>16$ from now on.

\paragraph{Short inputs.}
In the first branch $K\le r^J\le4\cdot2^J K$.
Use $J$ levels of the block procedure in Section~\ref{sec:blocks},
capping positions at $K$. Level $i$, for $1\le i\le J$, has $r^i$
operations with distance at most $r^{J-i+1}$ from the saved
boundary. These are refreshes, except for the last level which
performs the bit steps. There are at most $3^{J-1}$ tags.
Since $J$ is fixed, the bit lengths of the moduli are polynomial
in $n+2$ throughout. Inequality~\eqref{eq:linear-shelf} holds for
$K$ in place of $k$. Each level thus costs $O_J'(r^{J+1}H_n)$,
including the full scans, as required. This is a finite program
for each $J$. No depth choice depends on the input.

\paragraph{Long inputs.}
In the second branch put
\[
  L=2^{\floor{n/9}},\qquad w=L^2,\qquad B=2^w,\qquad
  t=\bit(\floor{K/w}+1),\qquad m=2^t,\qquad W=mw .
\]
Then $K\ge L^3$, $K\le W\le8K$ and $m\ge L$. We will use
\begin{equation}\label{eq:digits}
  L\le v,\qquad 3^n\le3^9 w H_n,\qquad 2^nL^3\le H_n .
\end{equation}
The strict rational tests are
$2\gamma^9<\sigma^9$, $3^9<4\gamma^9$ and $16<\gamma^3$.
For the first, $L H_n\le\sigma^n$ and the left side is integral.
For the second write $n=9q+s$, $0\le s<9$, and use
$3^n\le 3^8 4^q\gamma^n\le2\cdot3^8 wH_n$.
The last follows by grouping triples, using
$L^3\le2^{\floor{n/3}}$. In particular, $w^2\le H_n$ and
$2^n w\le H_n$.

\paragraph{The state of a row.}
Pad to $W$ bits and read $m$ digits, most significant first. A row
for $S$ starts with all cuts $U\dis V=S$ in order, each bearing a
flag $G=0$. In a step on digits $X,Y$ of radix $B$, the value of an
occurrence is
\[
         D=GB+X(U)+Y(V),\qquad 0\le D<3B .
\]
Let $P=P(S)$ be the least value in the row. Retain every occurrence
with $D=P$ or $D=P+1$, in order, replacing its flag by $D-P$.
The output of this step is $P$ and the new row. The old minimum
of the leading parts becomes $B$ times that minimum plus $P$.
The stored step output need not fit in a single digit.

To verify composition, take a high step with minimum $P_1$ followed
by a low step of radix $A$ with minimum $P_2$. A cut dropped in the
high step has joint value at least $A(P_1+2)$. A high minimizer
has joint value at most $AP_1+2A-2$. Thus a dropped cut can
neither minimize nor finish at distance one. For every retained
cut the joint value is $AP_1$ plus its value in the low step.
This proves that the joint minimum is $AP_1+P_2$ and the two
procedures yield identical lists with identical flags, even with
ties. For example, take radix four and three cuts with high
sums $2,3,4$ and low sums $6,1,0$. The high step keeps flags
$0,1$ and discards the last cut. The low step sees $6,5$ and
returns $5$. The combined minimum $4\cdot 2+5=13$ is attained
by the second cut. The first cut stays within one.

\paragraph{Allowance for one digit.}
Write $N_S$ for the current row length and $F_S$ for the number
discarded by this step. Define $N=\sum_S N_S$ and $F=\sum_S F_S$.
We shall prove an allowance of
\begin{equation}\label{eq:digitprice}
                 O_J'(wH_n+N+LF).
\end{equation}
The $F_S$ are accounting quantities. The program is given only the
digit tables and the rows. We need an inexpensive way to handle
rows where many occurrences realize the same one or two values.

\paragraph{A deterministic vote.}
Generate the list of primes of Section~\ref{sec:width} with
parameter $64(w+5)$ in place of its $r$. Its size $M$ is at
least $128(w+5)$ and at most $O_J'(w)$. The primes have
$O(n+1)$ bits. Generation costs $O_J'(w^2)$ by trial division.
For every such prime $p$ precompute the residues of $X,Y,B$
in tries. This costs $O_J'(2^n w^2)$, including the long
divisions, and fits $O_J'(wH_n)$ by \eqref{eq:digits}.
Assign prime number $j\bmod M$ in this list to occurrence $j$
of a row, numbering from zero. Repeating the list costs at most
$N_S+M$ positions. Form counts of the pairs $(p,D\bmod p)$ by
trie accumulation, using just the assigned prime for each entry.

For a candidate value $a$ in the row, give one vote for each
pair $(j,d)$ with $d\in\{-1,0,1\}$ and $D_j\equiv a+d\bmod p_j$.
Count all three displacements, including coincidences modulo two.
The counts give this score with three lookups per prime, using
the cached residues of the candidate. Pass at score at least
$N_S/2$.

Every survivor scores at least $N_S-F_S$. Suppose $N_S\ge M$
and $16 F_S<N_S$. An $a$ outside $[P-1,P+2]$ gives six
nonzero differences between $P,P+1$ and $a-1,a,a+1$.
Each has absolute value below $2^{w+5}$, hence at most $w+5$
distinct prime divisors. Each prime occurs at most $2N_S/M$
times. Thus the score is bounded above by
\[
      6(w+5)\frac{2N_S}{M}+3F_S < \frac{N_S}{2}.
\]
Under these assumptions a passing entry exists, and every passing
entry is within two of both possible survivor values.

Test prefixes of lengths $\min(N_S,2^j-1)$ for
$j=1,\ldots,\bit(N_S)+1$. As soon as a prefix contains a success,
use the first such entry and skip subsequent tests. If none passes,
use the first entry of the row. In a prefix without success, either
all entries are losses or $N_S\le 2F_S$, by the score of a survivor.
Such a prefix has length at most $2F_S$. Each tested prefix
therefore has length at most $4F_S+1$.

Each candidate test takes $O_J'(w)$ work in its own workspace.
Use the serial rule of Section~\ref{sec:peak}, copying only a short
result per test. An allowance of $O_J'(w+LF_S)$ per prefix suffices.
It covers one workspace and all the copies. Multiplying by $v+1$
covers the total work since $w=L^2$ and $v\ge L$. There are
$O(n+1)$ prefixes, counted even after success. Finally evaluate the
chosen value $a$ in full. With the histogram and list construction
this costs $O_J'(N_S+w+LF_S)$ per row, in addition to the shared
precomputation.

\paragraph{Exact reduction of the scan.}
For a table $Z$ of chosen values, protect the following twelve
equations on every cut by the individual certificates of
Section~\ref{sec:blocks}.
\[
 X(U)+Y(V)=Z(S)+u+c,\qquad
 u\in\{-1,1,-1-B,1-B\},\quad c\in\{-1,0,1\}.
\]
The query width $w+5$ suffices. The two bounds $2^n w\le H_n$
and $w^2\le H_n$ give allowance $O_J'(wH_n)$ for these searches.
Multiply the selected moduli and reduce the operand tables modulo
this product. Its bit length is polynomial in $n+2$. All ten tests
$D=Z(S)+d$ for the two flags and $-2\le d\le2$ are now exact
using short residues. This works for every occurrence, regardless
of how the chosen values were obtained.

First use $Z(S)=a$. Keep every entry failing all five tests for
its flag and one representative of each nonempty offset class.
This takes a constant number of short scans. The resulting list
contains every value present in the row and has length
\[
                  N'_S\le 16F_S+M+5.
\]
Indeed, when $N_S\ge M$ and $16F_S<N_S$, all the survivors are
in the five classes. In the other cases the bound follows from
the original length. An inaccurate vote can affect only the scan
length.

Group the resulting list by the quotient of the position by $L$.
Use $\floor{N'_S/L}+1$ groups and add the first entry of the
list to each, including a possible empty last group. Each has
at most $L+1$ entries. A serial call returns its minimum using
$O_J'(Lw)$ work. Copy all the minima and find their minimum by a
linear scan. The allowance per row is $O_J'(Lw+N'_S L)$.
This covers the grouping, one workspace, and the copies and final
scan because $w/L=L$. Again $v+1$ pays for all the work.
Summing gives $O_J'(wH_n+LF)$ by \eqref{eq:digits}.
The minima are exact. Use a second set of twelve searches with
$Z(S)=P(S)$ to mark the survivors and their flags on the
\emph{original} rows. These short scans cost $O_J'(N)$.
This proves \eqref{eq:digitprice}.

\paragraph{The whole tree.}
Build the initial rows by enumerating cuts in $O_J'(3^n)$ work.
The row length never increases. Over all $m$ digits,
$\sum N\le m3^n$ and $\sum F\le3^n$. Thus
\[
    \sum_{\text{digits}}(wH_n+N+LF)
         \le WH_n+(m+L)3^n
         \le (1+2\cdot3^9)WH_n .
\]
This is a worst-case sum on each input. It pays even for a row
consisting entirely of ties at every digit.

To avoid repeated long shifts, build a balanced tree top down.
Split each operand into equal halves by shifting right, shifting
the high half back and subtracting. At depth $i$ use a table of
$2^i$ pairs of arrays, indexed from zero. A child reads the
parent at half its index rounded down. The leaf loop carries
the active rows and prepends each table of step minima to a list.
Reverse the list and index it by position. Now merge upwards by
reading children $2j,2j+1$ for parent $j$, shifting the high minimum
and adding the low one. The composition proof gives the correct
minimum at every node, including the root. At any depth the sum
of the digit widths is $W$, and each minimum needs at most two
additional bits. Splitting or merging a level costs $O_J'(2^n W)$
including construction of the tries. The height, counter widths
and address lengths are polynomial in $n+\bit(K)+2$. Thus the
loop charges, reversal, all conversions, subtraction of the two
biases and extraction of both arrays fit the total allowance.

\paragraph{Final bounds.}
In \lean{MSSC.digit_convolution} the depth parameter is $J-1$.
For one exponent $e$ depending only on $J$, define
$D_0=(n+\bit(K)+2)^e K r$ and $I=2\cdot2^n(n+\beta+2)$.
The allowance $a$ satisfies
\[
    (v+1)a+I\le D_0(\floor{\sigma^n}+1),\qquad
        32a+I\le D_0(H_n+1).
\]
For fixed $\epsilon>0$ take $1/J<\epsilon$ and use
$K\le(n+1)(\beta+1)$ and $r\le 2(4K)^{1/J}$. A fixed power
of $\log(\beta+2)$ is $O_\epsilon((\beta+1)^{\epsilon-1/J})$
for this choice of $J$. This proves the claim at the smaller bases,
also allowing for polynomial overhead in the address length.

\paragraph{A fixed choice for quasilinear precision.}
Take $J=33554432$ and $q=\floor{n/(3J)}$. Then $r\le8\cdot2^q$.
Indeed in the short branch $\bit(K)\le\floor{n/3}+2$, and in
the long branch $r=1$. For $x=280873497,257998897$ check
\[
    1000034\, x^{4096}<10^6(x+3)^{4096},\qquad
    2\cdot(10^6)^{24576}<1000034^{24576}.
\]
Since $3J=4096\cdot24576$, this gives $2^q x^n\le(x+3)^n$.
Taking floors after division by $10^{8n}$ preserves the required
inequality with the integer multiplier $2^q$ on the left.
In particular,
\[
 r\big(\floor{(x/10^8)^n}+1\big)
        \le 16\big(\floor{((x+3)/10^8)^n}+1\big).
\]
Write $u=n+\bit(\beta+1)+2$. We have $K\le(n+1)(\beta+1)$
and $n+\bit(K)+2\le u^2$, since $K\le2^{n+\bit(\beta+1)}$.
Hence the same work and peak inequalities hold with
$D_0$ replaced by $u^{2e+5}(\beta+1)$ and bases $2.808735,2.579989$.
This is \lean{MSSC.quasilinear_convolution}. The bit implementation
in Section~\ref{sec:machine} adds a polynomial in $u$ and so has
the stated bounds as well.
\end{proof}

\section{Linear dependence on the bit bound}\label{sec:linear}

A direct pass over all cuts costs too much when a single comparison
can read an entire digit. In this section we first use only residues
modulo three. The predictions need no probability of success.
An incorrect one pays for a direct pass by eliminating a candidate.
The key is to check the predictions in time proportional to the
length of the operand tables up to a polynomial in $n$.

\begin{proof}[Proof of Theorem~\ref{thm:linear}]
In this proof $O'$ suppresses only a polynomial in $n+2$ in the
record model. Test $\beta\ge 2^{n^2+3n}$ on the original header.
The threshold has $O((n+2)^2)$ bits, and even charging for the full
header takes $O'(\beta+1)$ work. If the test fails, use the fixed
schedule of Theorem~\ref{thm:digits}. Then
\[
       n+\bit(\beta+1)+2\le n+(n^2+3n+2)+2=(n+2)^2,
\]
so its work and peak bounds suffice. We now suppose the test succeeds.

Use the same witness packing, bias, digit steps and balanced tree
as in Section~\ref{sec:digits}. Set
\[
 K=n+\beta+1,\qquad m=2^{3n},\qquad
 w=\floor{K/m}+1,\qquad W=mw,\qquad B=2^w .
\]
Thus $w\ge2^{n^2}$ and $K\le W\le2K$. The width $w$ pays for
\emph{any fixed polynomial} in $4^n$. Indeed for each fixed $d$,
$2dn\le n^2+d^2$, so $(4^n)^d\le 2^{d^2}w$. The procedure
below uses this observation only for computations on short data.

\paragraph{Predictions.}
Recall the current value $D_a=X(U)+Y(V)+G_a B$ of an entry
$a=(U,V,G_a)$. Write $b$ for the first entry of its row. Predict
\[
             c_a=((D_a-D_b+1)\bmod 3)-1 .
\]
This is exact for every difference in $\{-1,0,1\}$. Precompute
residues of the two tables and the radix in $O'(2^n w)$ work.
Form one equation per entry,
\begin{equation}\label{eq:prediction}
                 D_a-D_b-c_a=0 .
\end{equation}
These are homogeneous linear equations on
$M=2\cdot2^n+2$ columns representing the two tables, $B$ and
the constant one. Number the table columns by a binary encoding
of their masks. Even with coincidences the coefficients have absolute
value at most eight. Only a constant number in each row are nonzero.
The predictions and all coefficient vectors use just the residues,
the flags and the masks. There are at most $3^n$ equations.

\paragraph{Selecting original equations.}
We show how to choose at most $M$ of these equations whose
vanishing on any integer assignment implies all of them vanish.
Keeping the original equations allows each check to use just
two digit sums, subtraction and comparison with a small integer.
For completeness, the following elementary elimination procedure
bounds all intermediate bit lengths and needs no rational arithmetic.

Process equations in reverse list order. Maintain pivot rows
$b_1,\ldots,b_k$ with distinct positions $p_1,\ldots,p_k$.
The row $b_i$ is odd at $p_i$ and even at every $p_j$ with $j<i$.
To clear $z$, visit these rows in order, subtracting $b_i$ exactly
when the current coordinate $p_i$ is odd. The result is even
at all pivot positions.

Start a new equation with coefficient vector $v$ at $z=v$.
Clear it. If there is an odd coordinate, take the first such
position and the cleared vector as a new pivot. Select the
original equation and finish processing it. Otherwise divide
the cleared vector by two and repeat. After
\[
                       T=(2M+5)(M+1)
\]
halvings do a final clear, selecting a pivot if possible and
discarding the equation otherwise. The formal program uses
a fixed loop. If an odd coordinate appears it freezes the
pre-clear state, so the final clear gives exactly that pivot.
Whenever consecutive coefficient lists agree, the remaining
iterations just carry the list by reference. Indeed, clearing reads
only the listed coordinates and uses the same pivots each time.
The next list is therefore determined by the current one.
All iterations are charged, including those after stabilization.
For instance, after storing $(1,1)$ with first pivot, clearing
$(1,-1)$ yields $(0,-2)$. Halving reveals the second pivot.
A single parity test would miss the need for that equation.

For $L_k=8\cdot4^k$, at every coordinate $j$ we have
\[
                 8+\sum_{i=1}^k |b_i(j)|\le L_k .
\]
This holds initially. Within an equation the pre-clear bound
is $L_k$ by induction, since clearing adds at most $L_k$ in
absolute value and halving restores the bound. A new pivot
adds at most $2L_k$ to the sum, which proves the next bound.
The pivot positions are fresh, hence $k\le M$. Loop counts,
list operations and all integer bit lengths are polynomial
in $4^n$. In particular each coefficient has $O(M+1)$ bits.
The full short computation, including generating masks,
materializing vectors and selecting the equations, costs $O'(w)$.

Suppose the selected originals vanish on an assignment $x$.
By induction each pivot vanishes on $x$, since we cleared
using earlier pivots and divided only even rows. For a discarded
vector $v$, the $T$ halvings give integers $d_i$ and a vector $z$
such that, for $D=2^T$,
\[
                       v=Dz+\sum_i d_i b_i .
\]
For $0\le a<D$ consider
\[
 z_a=az+\sum_i\floor{a d_i/D}\, b_i,\qquad
 Dz_a=av-\sum_i((a d_i)\bmod D)\,b_i .
\]
Each coordinate of $z_a$ is bounded in absolute value by $L_M$.
If $z\cdot x\ne0$, the $D$ vectors have distinct values on $x$,
which is impossible because
\[
           (2L_M+1)^M\le 2^{(2M+5)M}<D .
\]
Thus $v\cdot x=0$. The vectors $z_a$ are used only in this proof.

\paragraph{The two outcomes.}
Test the selected originals with full-width arithmetic for
$O'(2^n w)$ work. If they pass, all predictions are exact by
the preceding argument. In each row set $c=\min_a c_a$.
The step minimum is $D_b+c$ and the survivors are precisely
the entries with $c_a-c\in\{0,1\}$, which is their new flag.
Finding the offsets and updating the ordered lists costs
$O'(w)$ on short data. Computing the full answers, including
the first value per row, costs $O'(2^n w)$.

If a test fails, a difference from the anchor has magnitude
at least two. That row loses at least one entry. For this
digit, scan all active entries directly, first for the exact
minimum in each row and then to produce the new flags and lists.
Indexing and grouping by mask preserve row order. These scans
cost $O'(3^n w)$, including allocation. A successful prediction
step may also eliminate entries, for instance when the anchor
lies strictly between two values at distance two.

\paragraph{Overall charge.}
Write $F_i$ for the number of losses at digit $i$. A failed
step has $F_i\ge1$ and the ordered lists never regain an
entry. Thus $\sum_i F_i\le 3^n$. Before polynomial factors,
the digit charge is bounded by
\[
 \sum_i (2^n w + F_i 3^n w)
       \le 2^n W+9^n w \le 2\cdot2^n W .
\]
This also pays for the initial enumeration since $m=8^n$.
The height of the balanced tree is $3n$, and all indices
among its nodes have $O(n+1)$ bits. A width header can have
more bits. Computing $w$ uses division by the short $m$, and
$W$ uses multiplication by $m$. Each costs $O'(K)$.
Splitting a node computes its half width by division by two.
Merging uses $w$ times a power of two of at most $3n+1$ bits.
Each such computation and both directions of the shifts cost
$O'$ of the node width. These charges, all array operations
and reversal of the list of leaf answers therefore fit in
$O'(2^n W)$. For $n=0$ the tree has one leaf and no internal
nodes. Packing, subtracting the biases, unpacking, and reading
and writing all arrays fit as well. Since $K\le(n+1)(\beta+1)$,
the work and cumulative allocation on this branch are
$O'(2^n(\beta+1))$.

In \lean{MSSC.linear_precision_convolution} the new branch
uses allowance parameter zero and the other branch retains $v$.
Both include the initial header test, including its charge
after multiplication by the allowance parameter plus one.
Indeed $v+1\le\floor{2.808735^n}+1$. As in
Section~\ref{sec:machine}, physically charging for address bits
adds a polynomial in $n+\log(\beta+2)+2$. The strictly linear
precision factor here is for the formal meters.
\end{proof}

\subsection{A bound with an additive exponential term}

\begin{proof}[Proof of Theorem~\ref{thm:additive}]
Use the second branch just described on \emph{every} input. Only
the charging argument changes.
Let $b$ denote the precision of the signed input to the digit program,
so $b=n+\beta$ after packing. As before $m=8^n$ and
$w=\floor{(b+1)/m}+1$. The padded length now satisfies
\[
                    b+1\le W\le b+1+m .
\]
The proofs of the predictions, selection, fallback and recovery need
only $w\ge1$. We can pay separately for the short operations and
the possible padding. Each leaf takes a polynomial in $4^n$ for
all its short operations. There are just $8^n$ leaves. Their total
short charge and the cost of the additional $m$ bits per table
entry are both $2^{O(n)}$ up to polynomial factors. The estimates
on long operands, including the bound on failures, still apply with
$W$ as above. This gives the claimed sum.

We detail the uniform estimate used in Lean. The three programs for
selecting original checks, finding the predicted minimum offsets, and
updating lists when the predictions hold have a common bound
\[
              B=2(4^n+2)^e,\qquad e\ge2,
\]
on their short data, uniformly in the digit width. In particular
the selection program includes construction of the equations.
All use this bound on actual encoded lists and dictionaries.
The exponent can be increased to cover all three because there are
only three fixed programs.

Use an accounting parameter $z\ge n$ satisfying
\begin{equation}\label{eq:credit}
                       B\le (z+2)(w+1).
\end{equation}
Then a polynomial in $z+2$ times the digit width covers each of
these short computations. This also pays for padding, since
$m\le B$ and $w\le b+2$. Thus the proof with the same digit tree
and the same loss estimate gives, for some fixed $\ell$, the bound
\[
                  (z+2)^\ell(2^n(b+1)+1)
\]
on the signed program with precision $b$. The parameter and the
proof of \eqref{eq:credit} are used only for accounting. The program
receives neither. In particular, under the old hypothesis
$w\ge2^{n^2}$, the inequality
$B\le 2^{4e^2+2e+1}2^{n^2}$ suffices to use $z=n+O(1)$.

Put $s=2^{2e+1}$ and $t=2^{(2e+3)n}$. We have $Bm\le st$.
If $b+1\ge t$, take $z=n+s$ because $m w\ge b+1$.
Otherwise take $z=n+st$. Now $z+2\le(n+s+2)t$ and
\[
          t^\ell(2^n(b+1)+1)
            \le 2\bigl(2^n(b+1+t^{\ell+1})+1\bigr).
\]
Both cases give the sum in the theorem with
$c=1+(2e+3)(\ell+1)$, after increasing the polynomial in $n$
for packing, recovery and I/O. This is \lean{MSSC.additive_convolution}.
The constants need not be known to run the program.
\end{proof}

\subsection{Trading work for space at linear precision}

\begin{proof}[Proof of Theorem~\ref{thm:trade}]
Pack each original left index into the low $n$ bits as in
Section~\ref{sec:indices}. In particular, pack \emph{before}
any splitting. The low bits must be comparable across different
leaves even when two cuts have the same sum and the same
least significant $m$ bits on the left. Apply the recursion of
Section~\ref{sec:sequential} down to dimension $m$ on these arrays
with bit bound $B=n+\beta$. At a leaf use Theorem~\ref{thm:linear}
and keep its array of minima. The local least indices it also
computes are charged and discarded. The induction in that recursion
applies to the packed sums, so decoding after the final merge returns
the desired arrays.

Write $d=n-m$, $R=2.808735$ and $H=2.579989$.
There are $3^d$ leaf calls, each taking
$(m+2)^{O(1)}(B+1)R^m$ work. Even for $m=0$, the total number of
array entries scanned at depth $i\le d$ satisfies
\[
              3^i2^{n-i}\le 3^d2^m\le 3^d R^m .
\]
Only one leaf workspace, bounded by
$(m+2)^{O(1)}(B+1)H^m$, is active. The copies at its ancestors
occupy at most $(n+2)^{O(1)}(B+1)2^n$ units.
The two conversions have work and cumulative allocation
$(n+2)^{O(1)}(\beta+1)2^n$ by the linear scans used for
Theorem~\ref{thm:linear}. The relation \lean{Tuned} also includes
the outer scans and control at cost $128\cdot2^n(n+2)^2(B+1)$ on
each meter. Since $B+1\le(n+2)(\beta+1)$ this proves the two bounds
with one polynomial, uniformly in the split parameter.

For the stated choice of $m$, the kernel checks, after scaling the
bases by $10^8$,
\[
  257998900^{2243}<2^{3067}(10^8)^{2243},\qquad
  (3\cdot10^8)^{824}280873500^{2243}<285889000^{3067}.
\]
The first gives $H^m\le2^n$. Put $r=2243n-3067m$, so
$0\le r<3067$ and $3067d=824n+r$. The second gives
\[
    (3^d R^m)^{3067}
      =(3^{824}R^{2243})^n(3/R)^r
      \le (2.858890^n)^{3067}\,2^{3067}.
\]
In \lean{MSSC.tradeoff_convolution}, replacing real powers of the
decimal bases by their floors plus one costs at most another factor
of two, absorbed into the common polynomial.
\end{proof}

\section{Limitations and checks}

The $J_*$ prime extensions and factors such as $m^{J_*}$ make
this an asymptotic result. We expect enumeration to win at accessible
sizes. We leave open whether the bounds of Theorem~\ref{thm:main}
can be achieved with $\cost(2^n)$ peak space, or whether another
way of sharing products can reduce the cost of forming the two
lists and reporting matches. We give no lower bound or practical
crossover precision for Theorem~\ref{thm:additive}.

\paragraph{Small instances.}
These empirical checks are separate from the proofs.
The Lean evaluators compare all outputs with submask enumeration on
30 signed instances through dimension five, including zero dimensions,
ties, opposite signs and magnitudes up to $2^{1025}-1$. Five cases
use loose bit bounds. For the programs taking just the input lists,
a separate test tries widths from zero upward to check the inferred
sizes. These instances use direct branches. Nine additional tests
exercise the actual sharing and correction programs on six coordinates,
including zero and repeated columns. Explicit sums check all eighteen
cells.

The interpreter uses four levels for the digit procedure. The proof
handles the full depth symbolically. The program of
Theorem~\ref{thm:additive} runs with the full digit count on both
sides of the threshold in Theorem~\ref{thm:linear}. Another 21 checks
of the adjustable recursion cover all depths through dimension three.

The Python tests implement sharing with shorter searches, check the
arithmetic certificates by exact fractions, and compare digit refinement
with enumeration. An independent recursion with direct leaf products
agrees on 12,291 outputs and their least indices. On 204 integer
matrices the pivot rule agrees with fraction-free elimination.
The rows $(1,1)$ and $(1,-1)$ illustrate why a single pass modulo
two could fail. They agree modulo two, yet both are needed over
the integers.

\end{document}